\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{microtype,booktabs,array,longtable,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Hodge conjecture for abelian varieties is equivalent to a uniform bound on cycle degrees at reductions of CM points},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\usepackage{xurl}
\setlist[enumerate]{leftmargin=*,itemsep=.35em}
\setlist[itemize]{leftmargin=*,itemsep=.25em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Qbar}{\overline{\mathbf Q}}
\newcommand{\A}{\mathcal A}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/algebraic-cycles-and-motives-workbench/tree/main/work/WB-0243/v1}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches/blob/main/works/WB-0243.md}
\title{The Hodge conjecture for abelian varieties is equivalent to a uniform bound on cycle degrees at reductions of CM points}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let $t$ be a flat rational Hodge class on a family of principally polarized complex abelian varieties over a connected Shimura variety. We prove that $t$ is algebraic on every fibre if and only if one integer $D$ has the following property: at every CM point, infinitely many good reductions carry effective cycles of degree at most $D$ whose difference represents a positive multiple of the specialized class, where the multiplier, the reduction, the geometric place and the auxiliary prime may vary. A positive pairing built from the addition law bounds the multiplier by the degrees, in every characteristic. Hence the rational Hodge conjecture for all complex abelian varieties is equivalent to such a bound in every special family; since the Hodge conjecture holds for CM abelian varieties (OpenAI; van Hoften and Sempliner), only the uniformity of the degrees is at stake. For a smooth projective variety over a number field the least degree at a good reduction equals the least degree over $\C$ at almost all places, and tends to infinity when the class is not algebraic. For abelian varieties every specialized Hodge class is algebraic, by OpenAI's proof of Milne's rationality conjecture, so a Hodge class is algebraic exactly when its reduction degrees are bounded on infinitely many places. For an abelian fourfold given by equations the table of all these minima is computable, using the Tate conjecture for abelian varieties over finite fields, which Milne deduces from the last two theorems. For unitary families of Weil type in dimensions four and eight we bound the degree of the locus of fibres that carry a Weil-detecting cycle of given degree; with Jaswal's effective Andr\'e--Oort theorem and the extended Riemann hypothesis (OpenAI) we give an explicit discriminant beyond which one such cycle at a CM point forces cycles of that degree on every fibre.
\end{abstract}

\section{How large must the cycles be?}
Fix a family of polarized abelian varieties and a rational cohomology class that stays of Hodge type throughout the family. At a point of complex multiplication recent work gives algebraic representatives for the class. To pass from these points to an arbitrary complex fibre one needs control over the degrees of those representatives. We identify exactly the control that suffices, including when the cycles are given only on reductions over finite fields.

Br\"unjes and Serp\'e studied a single smooth projective variety over $\Q$. They used ultraproducts to lift a class with uniformly bounded cycle complexity. Their rational-coefficient condition bounds both parts of a difference of effective cycles and the common denominator; the auxiliary prime is fixed and the cycles are over the residue fields \cite[Definition~2.3(ii) and Theorem~3.4]{BS}. On the complex side, Cattani, Deligne and Kaplan already explained how bounded degrees, the Baire theorem and Chow spaces control the locus of algebraic classes \cite[introduction, p.~483]{CDK}. Their Hodge-locus theorem addresses the locus where a flat integral class has Hodge type. Here the class already has that type, and the question is about cycles representing it. Bhattacharjee and Bhattacharya give qualitative propagation from CM fibres and a whole-or-meagre dichotomy for algebraicity \cite[Theorem~I.2(i)--(ii)]{BBDense}. A quantitative bound on the degrees turns density into a closed condition and can be tested in positive characteristic.
\subsection{The bound and its quantifiers}

If $(A,\theta)$ is a polarized abelian $g$-fold and $Z$ is an effective cycle of pure dimension $d$, set
\[
 \deg_\theta Z=\int_Z\theta^d.
\]
An effective integral cycle means a finite sum of integral subvarieties with nonnegative integer coefficients; the zero cycle is allowed. The word ``integral'' here refers to coefficients and does not require the cycle to be irreducible. When an irreducible reduced subvariety is intended, we say so explicitly.

\begin{definition}\label{definition-p1-special}
A \emph{special family with a Hodge class} consists of a connected component $S$ of a Shimura variety at neat level, a map
\[
 S\longrightarrow\mathcal A_{g,N},\qquad N\geq3,
\]
induced by a morphism of Shimura data, the pulled-back principally polarized abelian scheme $f:\A\to S$ with polarization $\theta$, and a nonzero global section
\[
 t\in H^0(S,R^{2p}f_*\Q(p))
\]
of type $(0,0)$ after the Tate twist, or equivalently type $(p,p)$ before the twist, at every point. For $s\in S(\C)$ define
\[
 c_t(s)=\min\left\{\max\{M,\deg_\theta Z^+,\deg_\theta Z^-\}:
 M t_s=\cl(Z^+)-\cl(Z^-),\ M\in\Z_{>0}\right\}.
\]
The cycles in this minimum are effective integral cycles of codimension $p$. The value is $+\infty$ if the set is empty. In this article a CM point of $S$ means a special point of its Shimura datum. Its image in the Siegel variety is then a CM abelian variety.
\end{definition}

A number-field model of a fibre means a polarized abelian variety over a number field $L\subset\C$ together with a specified identification of its complex fibre. It does not mean that $t_s$ is Galois invariant. At a good place $v$ of $L$, a geometric place above $v$ and a prime $\ell\ne\operatorname{char}k(v)$ determine the usual comparison and smooth proper specialization of $t_s$ to $\ell$-adic cohomology. The hypothesis on the map of Shimura data ensures that CM points have number-field models.

\begin{theorem}[Family criterion]\label{theorem-p1-family}
For a special family $(S,\theta,t)$, the following conditions are equivalent.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Every $t_s$, for $s\in S(\C)$, is algebraic.
\item The function $c_t$ is bounded on $S(\C)$.
\item The function $c_t$ is bounded on one Zariski-dense subset of $S(\C)$.
\item There is an integer $D\geq1$ such that, for every CM point $x$ and every number-field model of its fibre, infinitely many good places $v$ admit a geometric place above $v$, a prime $\ell\ne\operatorname{char}k(v)$, an integer $M\geq1$, and effective integral cycles $Z_v^\pm$ over $\overline{k(v)}$ satisfying
\[
 \operatorname{sp}_{v,\ell}(t_x)
 =\frac{\cl_\ell(Z_v^+)-\cl_\ell(Z_v^-)}{M},
 \qquad \deg_\theta Z_v^\pm\leq D.
\]
There is no bound on $M$ in this condition. The choices other than $D$ may depend on $x$ and $v$.
\end{enumerate}
In \textnormal{(iii)} any chosen Zariski-dense subset can be used, including a rational Hecke orbit in the connected component. In \textnormal{(iv)} the good places may be required to belong to any prescribed infinite set. Equivalently, the condition holds at all but finitely many good places of every model, with one uniform bound on the numerator degrees and on $M$, for every allowable $\ell$ and geometric place. ``Every model'' can be replaced by ``some model.''
\end{theorem}

\begin{theorem}[the Hodge conjecture as boundedness]\label{theorem-p1-global}
The rational Hodge conjecture holds for every complex abelian variety in every codimension if and only if, in every special family of Definition~\ref{definition-p1-special}, $c_t$ is bounded on the CM points. It is also equivalent to condition \textnormal{(iv)} of Theorem~\ref{theorem-p1-family} for every such family.
\end{theorem}

The quantifier on the degree is important. One bound works simultaneously for every CM point of a given family and class. A bound chosen anew at each point amounts only to algebraicity on that fibre, and this is now known: OpenAI proved the rational Hodge conjecture for every complex CM abelian variety \cite[Theorem~1.1]{OpenAICM}, and van Hoften and Sempliner gave a proof following that work \cite[Theorem~I]{vHS}. Milne's rationality conjecture is proved as well \cite[Theorem~1.1]{OpenAIRat}; Madapusi posted a revised version of that preprint \cite[Theorem~1.1]{Rationality}. With the CM theorem it shows that every rational Hodge class on an abelian variety over a number field specializes, at every good reduction, to the class of one rational algebraic cycle in all prime-to-$p$ realizations \cite[Corollary~6.4]{OpenAIRat}, and it gives the Tate conjecture for abelian varieties over finite fields, by Milne's deduction \cite[Theorem~3.1]{MilneHTS}. These theorems do not enter the proof of the equivalence. They show that what the equivalence asks beyond them is exactly the uniformity of the degrees.

The Hodge conjecture itself is known for abelian varieties of dimension at most five. Markman proved that the Weil classes on all abelian fourfolds of Weil type are algebraic \cite{Markman}, and with the description of Hodge classes in these dimensions by Moonen and Zarhin \cite{MZ} this gives the conjecture in dimension at most five, as Markman notes \cite{Markman26}. So in every special family of relative dimension at most five the bound of Theorem~\ref{theorem-p1-family} exists. Dimension six is the first case in which it is not known in general.

For a fixed variety, prime-by-prime comparison gives somewhat more. In a good geometric fibre take the least $D$ allowing a difference of effective cycles of degrees at most $D$ equal to a positive integral multiple of the specified class. Permit the geometric place and auxiliary prime to vary, and assign the value $+\infty$ to an empty minimum. We first state the exact conclusion.
\begin{theorem}[Eventual minimum-degree dichotomy]\label{theorem-p1-ghosts}
Let $X$ be smooth and projective over a number field in $\C$, equipped with an ample line bundle and a rational Betti class of degree $2p$ and twist $p$. Write $b_0$ for its least numerator degree over $\C$ and $b_v$ for the minimum just defined at $v$. If $b_0<\infty$, then $b_v=b_0$ for all but finitely many good places $v$. If $b_0=\infty$, then for each integer $D$ only finitely many good places satisfy $b_v\leq D$. The same statements hold when the cost also bounds $M$, as in $c_t$.
\end{theorem}

All three theorems use only the classical geometric inputs cited in their proofs. For a marked abelian fourfold with a known upper bound, Theorem~\ref{theorem-p1-compute-minima} computes every exceptional minimum; its finite-field step uses the Tate conjecture for abelian varieties over finite fields. Corollary~\ref{corollary-p1-prime-choice} gives a finite choice of primes for the one-prime test. The Galois-orbit application below uses the Andr\'e--Oort theorem; its effective refinement uses Jaswal's effective Andr\'e--Oort theorem and the extended Riemann hypothesis.

\subsection{An explicit degree for a unitary family}
For the Gaussian and Eisenstein families one can make the degree of a bounded detector locus explicit. This converts a cycle degree in one abelian fibre into the geometric degree needed for an effective Andr\'e--Oort test.
\begin{theorem}[Degree of the detector locus]\label{theorem-p1-theta-degree}
Let $g=2n\in\{4,8\}$, $s=n^2$, and $K=\Q(i)$ or $\Q(\sqrt{-3})$. Fix a principally polarized integral symplectic lattice with a compatible full $\mathcal O_K$-action of signature $(n,n)$. Call a reduced irreducible $n$-fold a detector if its class projects nontrivially to the extreme $K$-eigensummands $\bigwedge^{2n} H^1_\sigma\oplus\bigwedge^{2n} H^1_{\bar\sigma}$ of middle cohomology after scalar extension, for the two embeddings $\sigma,\bar\sigma$ of $K$. Write $\mathcal D_D$ for the locus admitting a detector of $\theta$-degree at most $D$. On a connected unitary component $S$ with level three on the underlying symplectic representation use the Baily--Borel extension of the canonical bundle to measure degrees. For $D\geq1$ the sum of $\max(1,\lceil\deg C\rceil)$ over the closures $C$ of the geometric irreducible components of $\mathcal D_D$ is bounded by
\[
  H_g(D)=I_g\,g^s k(2b)^R,
  \qquad I_g=3^{g^2}\prod_{j=1}^g(3^{2j}-1),
\]
where, successively,
\begin{gather*}
 N=8^g-1,\quad k=8^nD,\quad c=\binom{N+k}{k}^{n+1},
 \quad R=(N+1)c-1,\\
 l=(N+1)^k,\quad h=(n+1)k,\quad t=l(h-1)+1,\quad b=\binom{l+t-1}{t}.
\end{gather*}
If $\mathcal D_D=S$, its degree is at most $I_g g^s4^{N-s}$.
\end{theorem}
For fixed $g$, this integer is computable without equations for the individual CM fibre. The analytic discriminant bound in Corollary~\ref{corollary-p1-jaswal-forcing} rests on Jaswal's effective Andr\'e--Oort theorem, an unrefereed preprint. It uses that source's computable datum constant $C_\varepsilon$; it does not give its numerical value.
For a full relative-Weyl point the ordinary reductions remain geometrically simple, with the same endomorphism field (Proposition~\ref{proposition-p1-weyl-ordinary}). Under the adjoint-level hypotheses of Corollary~\ref{corollary-p1-full-effective}, with the extended Riemann hypothesis in place of the zero-free half-planes, the explicit threshold of Proposition~\ref{proposition-p1-sharp-orbit} has leading exponent $768$ in $H$ for a fourfold and $10\,569\,646\,080$ for an eightfold. The estimates use the actual point orbit under successive Hecke intersections and the logarithmic CM height bound in the proof of that corollary.
\section{Proof overview}
A bound on degrees puts both effective cycles into one projective parameter space of finite type. Their class difference is flat there. A connected component can represent at most one multiple of the nonzero flat section; properness makes the image of each qualifying component closed. Baire category makes a countable cover by such loci a uniform bound on the entire base. Density lets us check a fixed bound at CM points.

For one fibre over a number field, discard the primes supporting vertical parameter components. Every pair in a remaining reduction lies on the specialization of a characteristic-zero component. On a strict henselian trait the ambient cohomology is constant and the universal classes are compatible with specialization. A pair representing a multiple of the given class therefore lifts \emph{as a class and with its degrees}; an individual subscheme need not lift as a section over the same local ring. This argument works one prime and one coefficient theory at a time. On abelian varieties the mixed part of the addition pullback of the polarization measures the size of the multiplier by an intersection number.
\section{Proper parameter spaces for bounded cycles}
\label{sec:parameters}

This section isolates the boundedness and cycle-class facts needed in both characteristics. We keep the use of Hilbert schemes explicit because arbitrary nonreduced subschemes of bounded degree need not have bounded Hilbert polynomials.

\begin{lemma}[Cycle parameter spaces]\label{lemma-p1-parameters}
Let $T$ be noetherian and let $f:X\to T$ be smooth and projective of relative dimension $g$, with a relatively ample line bundle of class $\theta$. Fix $0\leq d\leq g$ and $D\geq1$. There is a projective $T$-scheme $H_D$ whose geometric points give all pairs of effective integral $d$-cycles of $\theta$-degree at most $D$. Each universal pair has cycle classes which, for $\ell$ invertible on the base, are sections of the pullback of $R^{2g-2d}f_*\Q_\ell(g-d)$. These sections commute with base change. The corresponding assertion holds in Betti cohomology over $\C$. The assertion also holds for a polarized abelian scheme without a chosen line bundle representing its polarization.
\end{lemma}

\begin{proof}
A sufficiently high fixed power of the relatively ample line bundle is relatively very ample. In the abelian case the polarization morphism $\lambda:\A\to\A^\vee$ and the normalized Poincar\'e bundle give, by pullback under $(1,\lambda)$, a relatively ample line bundle of class $2\theta$; one uses a fixed very ample power of this bundle instead. The choice changes the degree bound by one fixed factor and has no effect on the argument.

By SGA~6, XIII, Definition~6.9 and Corollary~6.11 \cite{SGA6}, the Hilbert polynomials of integral $d$-dimensional subvarieties of bounded degree belong to a finite set. An effective cycle of $\theta$-degree at most $D$ contains at most $D$ integral components counted with their multiplicities, since every nonzero integral subvariety has positive integer degree. Enumerate all tuples of these finitely many polynomials for which the sum of the leading degrees is at most $D$ in the $\theta$ normalization. Include the empty tuple for the zero cycle.

For each pair of tuples take the corresponding fibre product of relative Hilbert schemes. Take the standard finite projective Hilbert schemes locally in a projective embedding, or their intrinsic polarized relative Hilbert schemes if the embedding is given by a projective bundle. Their finite disjoint union is projective over $T$ by FGA, Expos\'e~221, Theorem~3.2 and its specialization to the Hilbert functor \cite{FGA}. At any point take the top-dimensional fundamental cycles of the universal subschemes and add them. All such cycles have the specified degree, including at nonreduced limits, and every effective cycle occurs by using its integral components with repetition. The construction does not claim to parametrize every nonreduced subscheme of bounded degree.

For a universal subscheme $Z$ flat over its parameter scheme $H$, its fibres have dimension $d$. Write $f_H:X_H\to H$ and $h:Z\to H$. Restriction followed by trace gives
\[
 R^{2d}(f_H)_*\Q_\ell(d)\longrightarrow
 R^{2d}h_*\Q_\ell(d)\xrightarrow{\operatorname{Tr}_h}\Q_\ell.
\]
The trace exists and commutes with base change by SGA~4, XVIII, Theorem~2.9 \cite{SGA4}. Poincar\'e duality for the smooth proper map $f_H$, in XVIII, Theorem~3.2.5, identifies this functional with a section of $R^{2g-2d}(f_H)_*\Q_\ell(g-d)$. On every geometric fibre it is the class of the fundamental cycle, with scheme-theoretic multiplicities. Add these sections over the tuple. Their compatibility with algebraic cycle classes is SGA~$4\frac12$, Cycle, construction~2.3.1, Definition~2.3.2, Lemma~2.3.7 and Theorem~2.3.8 \cite{SGA45}. Comparison on the smooth complex fibres is SGA~4, XI, Theorem~4.4, together with the cycle-class compatibility. This also proves the last assertion.
\end{proof}

\begin{lemma}[Closed class loci]\label{lemma-p1-closed}
Let $f:X\to S$ be a smooth projective family with a relatively ample class over a connected smooth complex algebraic variety, and let $t$ be a nonzero global rational cohomology section. For each integer $C\geq1$, the locus
\[
 S_C=\{s\in S(\C):c_t(s)\leq C\}
\]
is Zariski closed.
\end{lemma}

\begin{proof}
On the parameter scheme $H_C$ of Lemma~\ref{lemma-p1-parameters}, and for a fixed $1\leq M\leq C$, the difference of the two cycle-class sections minus $Mt$ is a section of the pullback of one fixed $\Q_\ell$ local system from $S$. Comparison on each smooth fibre identifies its vanishing with the required Betti equality. Its zero locus is a union of connected components. There are finitely many such components, and each is algebraic and both open and closed. Thus the zero locus is proper over $S$, and its image is closed. The union of these images for the finitely many possible $M$ is precisely $S_C$.
\end{proof}

\begin{lemma}[An unrestricted multiplier is automatically bounded]\label{lemma-p1-components-multiplier}
In the setting of Lemma~\ref{lemma-p1-closed}, fix $D$. Among all equations
\[
 Mt_s=\cl(Z^+)-\cl(Z^-),\qquad
 M\in\Z_{>0},\quad \deg Z^\pm\leq D,
\]
only finitely many values of $M$ occur, as $s$ and the cycles vary. In particular the locus defined by a bound on the two numerator degrees alone is Zariski closed, even without a Hodge-type assumption on $t$.
\end{lemma}

\begin{proof}
On $H_D$, let $\gamma$ be the difference of the universal cycle classes. Both $\gamma$ and the pullback of $t$ are flat sections. If $\gamma=Mt$ at one point of a connected component, the equality holds throughout that component. Two distinct values $M,M'$ on the same component would give $(M-M')t=0$, contrary to the nonvanishing of the global flat section $t$. There are finitely many connected components of $H_D$, so there are finitely many possible multipliers. The desired locus is the image of the union of the components on which one of these equalities holds; this union is proper over $S$.
\end{proof}

The preceding lemma is qualitative and applies to arbitrary smooth projective families. The pairing in the next section supplies an explicit multiplier bound in the abelian case, without needing to count components of a parameter space.

\begin{proposition}[Uniformity over a complex base]\label{proposition-p1-complex}
In Lemma~\ref{lemma-p1-closed}, assume that $t$ is a Hodge class on every fibre. Algebraicity on every fibre, boundedness of $c_t$ on all fibres, and boundedness of $c_t$ on one Zariski-dense set are equivalent.
\end{proposition}

\begin{proof}
Algebraicity says that $S(\C)=\bigcup_{C\geq1}S_C$. Since $S$ is smooth and connected, it is irreducible. A proper algebraic closed subset has empty interior in its complex manifold. A nonempty relatively compact analytic coordinate ball is a Baire space after passing to a smaller closed ball; it cannot be a countable union of such subsets. Hence some $S_C$ equals $S$. Conversely, a closed subset $S_C$ containing a Zariski-dense subset equals $S$, and finite $c_t(s)$ means algebraicity. Boundedness on all fibres implies boundedness on any subset.
\end{proof}

\section{A positive algebraic pairing bounds the denominator}
\label{sec:positive}

We now bound the multiplier using a pairing which remains available in positive characteristic. This is the part that turns a degree bound into a complexity bound.

On $A\times A$ let $\theta_1,\theta_2$ denote the pullbacks of $\theta$. For addition $m$ and difference $a$, put
\[
 H=\theta_1+\theta_2,\qquad P=m^*\theta-H.
\]
The theorem of the square gives $a^*\theta=H-P$ and $m^*\theta=H+P$. In particular $H+P$ and $H-P$ are nef.

\begin{lemma}[The Poincar\'e pairing]\label{lemma-p1-positive}
Let $t\ne0$ be a real Hodge class of codimension $p$ on a polarized complex abelian $g$-fold and put $d=g-p$. Then
\[
 q_t=\left|\int_{A\times A}(t\boxtimes t)P^{2d}\right|>0.
\]
If $t$ and $\theta$ vary as flat sections in a connected family of Hodge classes, $q_t$ is constant. For effective $d$-cycles $Z,Z'$ over any algebraically closed field,
\begin{equation}\label{eq:nef}
 \left|\int_{Z\times Z'}P^{2d}\right|
 \leq \binom{2d}{d}\deg_\theta Z\deg_\theta Z'.
\end{equation}
Consequently, if $Mt=\cl(Z^+)-\cl(Z^-)$, then
\begin{equation}\label{eq:denominator}
 M^2q_t\leq \binom{2d}{d}
       (\deg_\theta Z^++\deg_\theta Z^-)^2.
\end{equation}
The same inequality holds for a smooth proper specialization of the equation.
\end{lemma}

\begin{proof}
Let $V=H_1(A,\R)$, let $J$ be its complex structure, and let $E$ be the Riemann form of $\theta$. Choose the convention in which $G(u,v)=E(u,Jv)$ is positive definite. Let $x\in\bigwedge^{2d}V$ be Poincar\'e dual to $t$. In symplectic coordinates, the mixed part of $m^*\theta$ is the bilinear form $E$ between the two copies of $V$. Expanding its $2d$-th power gives
\[
 \left|\int_{A\times A}(t\boxtimes t)P^{2d}\right|
 =(2d)!\,\left|(\bigwedge^{2d}E)(x,x)\right|.
\]
Here the exterior-power form is defined on decomposable vectors by
\[
 (\bigwedge^r E)(u_1\wedge\cdots\wedge u_r,
 v_1\wedge\cdots\wedge v_r)=\det(E(u_i,v_j)).
\]
The factorial counts the permutations of the mixed factors; the sign disappears under the absolute value. Since $x$ has homological type $(-d,-d)$, $\bigwedge^{2d}J$ fixes $x$. Therefore
\[
 (\bigwedge^{2d}E)(x,x)
 =(\bigwedge^{2d}G)(x,x)>0.
\]
The last inequality is positive definiteness of the exterior-power metric. Constancy follows because the original integral contains only flat classes.

Write $U=H+P$ and $V'=H-P$. All mixed intersections of $U$ and $V'$ with the effective cycle $Z\times Z'$ are nonnegative. Expanding $(U-V')^{2d}$ and applying the triangle inequality, then using $U+V'=2H$, gives
\[
 \left|\int_{Z\times Z'}P^{2d}\right|
 \leq\int_{Z\times Z'}H^{2d}
 =\binom{2d}{d}\deg_\theta Z\deg_\theta Z'.
\]
Only the term of degree $d$ on each factor survives in the final expansion. This argument is intersection theory with nef divisor classes and works in every characteristic. Apply it to the four products arising from $(Z^+-Z^-)\times(Z^+-Z^-)$ to obtain \eqref{eq:denominator}. Smooth proper specialization preserves the pairing and the intersection numbers, so it preserves the same positive rational number $q_t$ and the same inequality.
\end{proof}

\begin{corollary}\label{corollary-p1-denominator}
If both numerator degrees are at most $D$ in a connected family, then
\[
 M\leq 2D\sqrt{\binom{2d}{d}/q_t}.
\]
Thus bounded numerator degrees alone are equivalent to bounded $c_t$ on any subset of that family.
\end{corollary}
\begin{proof}Use $q_t>0$ in Lemma~\ref{lemma-p1-positive} and take the positive square root of its last inequality.\end{proof}

\begin{example}\label{example-p1-elliptic-pairing}
On a principally polarized elliptic curve, take $t=r\theta$, with $r\in\Q_{>0}$, and $p=g=1$. Then $d=0$ and $q_t=r^2$. An equation $Mt=[Z^+]-[Z^-]$ says $Mr=\deg Z^+-\deg Z^-$, so the denominator inequality becomes the elementary estimate $Mr\leq\deg Z^++\deg Z^-$. The same argument in higher dimension uses the Poincar\'e pairing instead of the degree map.
\end{example}

\section{Lifting from one nonexceptional reduction}
\label{sec:lifting}

Properness turns infinitely many reductions into a characteristic-zero cycle. The exceptional set depends on the variety and the degree bound; no bound for its size or largest prime is asserted.

\begin{proposition}[Lifting bounded numerator degrees]\label{proposition-p1-lift}
Let $(X,\theta)$ be a smooth projective variety with an ample line bundle over a number field $L\subset\C$, let $t\in H^{2p}(X(\C),\Q(p))$, and fix $D\geq1$. There is a finite set $E_D$ of finite places of $L$ such that the following holds. If $v\notin E_D$ is a good place, and for one geometric place over $v$ and one allowable prime $\ell$ the specialization of $t$ equals
\[
 (\cl_\ell Z^+-\cl_\ell Z^-)/M
\]
with $M\in\Z_{>0}$ and effective cycles of degrees at most $D$, then there are effective cycles $Y^\pm$ on $X_{\Qbar}$ of degrees at most $D$ with
\[
 Mt=\cl(Y^+)-\cl(Y^-)
\]
in Betti cohomology. Neither Galois invariance nor absolute Hodgeness of $t$ is required.
\end{proposition}

\begin{proof}
Spread the smooth projective variety and its ample line bundle over $R=\mathcal O_L[1/b]$ for a nonzero integer $b$. Construct $H_D\to\Spec R$ by Lemma~\ref{lemma-p1-parameters}. It has finitely many irreducible components. Those which do not dominate $\Spec R$ are supported over finitely many closed points; put these places, and the excluded places of the model, in $E_D$.

Let $z\in H_D(\overline{k(v)})$ represent the two given cycles. It lies on a horizontal irreducible component, since the vertical ones have been discarded. To see the specialization with its geometric choices, pass to the strict henselization $R^{\mathrm{sh}}$ at the chosen geometric place. The reduced structure on a horizontal irreducible component of $H_D$ is torsion-free over the Dedekind base, hence flat. After this base change, every point on it is a specialization of a point in its generic fibre: flat morphisms of finite presentation are open, so generizations lift under flat morphisms \cite[Tag 03HV]{Stacks}. Choose a geometric generization $\eta$ over a geometric generic point of this trait. Identify algebraic closures through the chosen geometric place. With this convention a change of branch acts on the parameter point and the ambient cohomology together.

Smooth proper base change with constant coefficients, SGA~4 XVI, Corollary~2.2, identifies the cohomology of the generic and special fibres over the strictly henselian trait. These coefficients satisfy the local-constancy hypothesis added in the SGA~$4\frac12$ erratum. The class $t_\ell$ extends to a constant section on this trait; it need not extend to the original arithmetic base. The universal cycle-class sections commute with specialization. Their equality with $Mt_\ell$ at $z$ therefore holds at $\eta$.

The generic parameter component containing $\eta$, after passage to an algebraically closed characteristic-zero field, descends to a component over $\Qbar$. That component has a $\Qbar$-point, and the classes of its universal cycles are constant on each connected component because the ambient variety is fixed. Choose such a point on the component of $\eta$. Its cycles have the same degrees and satisfy the same $\ell$-adic equation on $X_{\Qbar}$. Comparison with Betti cohomology, and injectivity of extension of scalars from $\Q$ to $\Q_\ell$, give the stated rational equation. All choices can be made compatibly with the original embedding $L\subset\C$ and geometric place. Inertia acts trivially on the cohomology of a good fibre, so the choice of a compatible generization does not alter the class being lifted.
\end{proof}

\begin{proposition}[Spreading an algebraic class]\label{proposition-p1-spread}
In Proposition~\ref{proposition-p1-lift}, if an equation $Mt=\cl(Y^+)-\cl(Y^-)$ with numerator degrees at most $D$ holds over $\C$, the cycles can be chosen over $\Qbar$ with the same degrees. At all but finitely many good places of any model the specialized equation holds over the residue algebraic closure, for every allowable $\ell$ and geometric place, with the same $M$ and the same degree bound.
\end{proposition}

\begin{proof}
The complex point of $H_D$ giving the cycles belongs to a connected component of $H_{D,\Qbar}$ after extension of scalars. That component has a $\Qbar$-point and has constant cycle classes, giving the descent. Its point is defined over a finite extension $L'/L$. Properness of $H_D$ extends it over every valuation ring of $L'$ above the chosen arithmetic base. Taking the fundamental cycles of the special fibres preserves the degrees. Compatibility of cycle classes with specialization gives the equation. The argument works with the fixed geometric place by choosing a place of $L'$ above it. Only finitely many places were excluded in making the model and its parameter scheme.
\end{proof}

\section{Special families and the proof of the equivalence}
\label{sec:shimura}

Special families connect the complex boundedness statement to all abelian varieties, because every rational Hodge class occurs in one and its CM points are dense.

\begin{lemma}[Every class occurs in a special family]\label{lemma-p1-shimura}
Every nonzero rational Hodge class on a complex abelian variety is, after pullback by an isogeny from a principally polarized abelian variety, the value of a section in Definition~\ref{definition-p1-special}. CM points are dense in each connected Shimura variety, and a rational Hecke orbit in a fixed connected component is dense.
\end{lemma}

\begin{proof}
A polarized complex abelian variety admits an isogeny from a principally polarized abelian variety. One elementary description is to take a symplectic basis $e_i,f_i$ of its homology lattice with $E(e_i,f_j)=d_i\delta_{ij}$, choose an integer $m$ divisible by all $d_i$, and pass to the sublattice generated by $e_i$ and $(m/d_i)f_i$. The form $E/m$ is integral and unimodular on that sublattice and remains a positive Riemann form. The corresponding torus $B$ is principally polarized and maps by an isogeny $\phi$ to the original variety. If $\phi^*t$ is algebraic, then so is $t$, because $\phi_*\phi^*t=(\deg\phi)t$.

Let $h$ describe the polarized rational Hodge structure on $H_1(B,\Q)$ and let $G$ be its Mumford--Tate group inside the corresponding group of symplectic similitudes. The pair $(G,X)$, where $X$ is the $G(\R)$-conjugacy class of $h$, is a Shimura datum of Hodge type. Indeed the Hodge types in its adjoint representation are $(-1,1),(0,0),(1,-1)$; polarization gives the Cartan involution; and minimality of the Mumford--Tate group excludes an adjoint rational factor on which $h$ is trivial. The inclusion in the symplectic similitude group is a morphism of Shimura data. At neat level it gives the required algebraic map to $\mathcal A_{g,N}$ \cite[\S\S5--7]{MilneSV}.

The tensor $\phi^*t$ with its Tate twist is fixed by $G$. It therefore gives a global section on the component containing $B$, and conjugation of $h$ by $G(\R)$ preserves its Hodge type. This proves the first assertion.

A Shimura datum has special points, namely homomorphisms factoring through rational tori. Their existence follows by approximating a regular element in a suitable real Cartan algebra by a rational regular element and taking its rational centralizer; the resulting real torus is conjugate to the original one. Real approximation for connected linear algebraic groups over $\Q$ says that $G(\Q)$ is dense in $G(\R)$ \cite[Theorem~5.4]{MilneSV}. Conjugating one special point by these rational points therefore gives a dense set in each relevant connected component. More generally the same approximation applied to any point gives density of its rational Hecke orbit. A morphism of Shimura data sends special points to special points. In the Siegel variety these are CM abelian varieties and are defined over number fields. This is the only arithmetic property of special points used here.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{theorem-p1-family} and \ref{theorem-p1-global}]
Proposition~\ref{proposition-p1-complex} proves the first three equivalences in the family theorem. If $c_t\leq C$ everywhere, Proposition~\ref{proposition-p1-spread} applied to each CM fibre gives the arithmetic condition with $D=C$, even at all but finitely many places and with $M\leq C$. This also gives the assertion for any prescribed infinite set of good places.

Conversely, assume the arithmetic condition with bound $D$. At each CM point, infinitely many places guarantee one outside the finite exceptional set of Proposition~\ref{proposition-p1-lift}. That proposition gives a characteristic-zero equation with numerator degrees at most $D$. Corollary~\ref{corollary-p1-denominator} gives
\[
 c_t(x)\leq
 \max\left\{D,\left\lceil 2D\sqrt{\binom{2g-2p}{g-p}/q_t}\right\rceil\right\}.
\]
This bound is independent of $x$ because $q_t$ is constant in the family. CM density and the closed-locus argument prove algebraicity at every point. The argument used one auxiliary prime at one suitable place for each $x$ and made no comparison between distinct auxiliary primes. It also shows that one model is enough.

If the rational Hodge conjecture holds for all abelian varieties, condition (i) holds for every special family, so all the stated boundedness conditions follow. In the other direction, Lemma~\ref{lemma-p1-shimura} places an arbitrary Hodge class, after an isogeny, in such a family. The family theorem makes that pullback algebraic, and isogeny pushforward makes the original class algebraic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-p1-ghosts}]
For $t=0$ all the numerator-degree minima are zero, and all the minima for the cost bounding $M$ are one, so both assertions are immediate. Suppose $t\ne0$. When $b_0<\infty$, choose a characteristic-zero equation realizing that minimum. Proposition~\ref{proposition-p1-spread} gives $b_v\leq b_0$ outside finitely many places. If $b_0\geq2$, Proposition~\ref{proposition-p1-lift} with $D=b_0-1$ gives $b_v\geq b_0$ outside another finite set. If $b_0=1$, smooth proper specialization makes $b_v=0$ impossible. If $b_0=\infty$, infinitely many places with $b_v\leq D$ would give a characteristic-zero equation by Proposition~\ref{proposition-p1-lift}, a contradiction. For the cost bounding $M$, the same lifting preserves the specific multiplier and the same spreading preserves it, so the argument is identical.
\end{proof}

For abelian varieties the specialized classes are always algebraic, and the dichotomy becomes a criterion.

\begin{corollary}[Abelian varieties over number fields]\label{corollary-p1-abelian-reductions}
Let $A$ be an abelian variety over a number field $L\subset\C$, with an ample line bundle, and let $t$ be a rational Hodge class on $A(\C)$. Then $b_v<\infty$ at every good place $v$. The class $t$ is algebraic if and only if $b_v$ is bounded on some infinite set of good places. In that case $b_v=b_0$ at all but finitely many good places; otherwise $b_v\to\infty$.
\end{corollary}

\begin{proof}
Let $v$ be a good place and choose a geometric place above it. By \cite[Corollary~6.4]{OpenAIRat}, applied to $A$ over $\Qbar$, there is one rational algebraic cycle on the reduction whose $\ell$-adic class is the specialization of $t$ for every $\ell$ different from the residue characteristic. Multiply it by a positive integer $M$ that clears its denominators, and write the result as $Z^+-Z^-$ with effective integral cycles $Z^\pm$. Then $Mt$ specializes to $\cl_\ell(Z^+)-\cl_\ell(Z^-)$, so $b_v\leq\max\{\deg Z^+,\deg Z^-\}<\infty$. The remaining assertions are Theorem~\ref{theorem-p1-ghosts}.
\end{proof}

Thus, for abelian varieties over number fields, the rational Hodge conjecture says precisely that no rational Hodge class has reduction degrees tending to infinity. For a general smooth projective variety, a class which is algebraic at every good reduction but not in characteristic zero would have reduction degrees escaping every fixed bound; this describes such a class and does not assert that one exists. Moreover, for fixed $A$ and $D$, one good place outside the finite set $E_D$ suffices for lifting. Making that finite set effective and uniform in a CM family is a separate problem.

\section{Equations for a one-prime test}
For a fixed fibre the excluded places can be bounded by an integer calculated from the equations of its parameter space. Write $R=\mathcal O_L[1/b]$, where $b$ is a nonzero algebraic integer, and use the model and $H_D$ of Proposition~\ref{proposition-p1-lift}.

\begin{proposition}[An arithmetic certificate]\label{proposition-p1-certificate}
Suppose $H_D$ is given by a finite affine cover $\operatorname{Spec} R[z]/I_j$, with generators of each $I_j$ specified. A monic Gr\"obner basis computation over $L$ gives a nonzero $a_D\in\mathcal O_L$ such that every good $v\nmid ba_D$ satisfies the lifting conclusion of Proposition~\ref{proposition-p1-lift} simultaneously for all rational Betti classes, multipliers and allowable auxiliary primes. In particular, if $b_0=\infty$, then
\[
       \mathrm N v> |\mathrm N_{L/\Q}(ba_D)|\quad\Longrightarrow\quad b_v>D.
\]
The primes supporting vertical components are exactly the nonzero contractions to $R$ of minimal primes on the charts.
\end{proposition}

\begin{proof}
On each chart choose a term order. Compute a monic Gr\"obner basis of $I_jL[z]$, the expressions of its elements in the given generators and vice versa, and the reductions to zero of the $S$-polynomials. Clear the denominators in this finite collection of identities, including the coefficients of the basis elements themselves. Multiply the denominators for all charts and remove denominators already inverted in $R$ to obtain $a_D$. Over $R[1/a_D]$ monic division shows the standard monomials span each quotient. They are independent since their images after scalar extension to $L$ are independent. Thus every chart is flat over the localized base. Every point over $v\nmid ba_D$ has a generization over the generic point, so the argument of Proposition~\ref{proposition-p1-lift} applies with its original $M$ and $D$. The norm inequality excludes all divisors of $ba_D$. Finally a component meeting a chart has a minimal generic prime there, and its image is supported at a finite place precisely when that prime contracts nontrivially. Embedded torsion can enlarge the calculated list.\end{proof}
\subsection{Selecting a finite set of reductions}
\begin{corollary}[Finite prime selection]\label{corollary-p1-prime-choice}
Choose a positive rational integer $B$ divisible by all rational primes excluded by the model or by the certificate $ba_D$ of Proposition~\ref{proposition-p1-certificate}. Local equations of numerator degree at most $D$ at places above distinct rational primes whose product exceeds $B$ suffice to obtain a characteristic-zero equation of the same degree and with one of their multipliers. For either choice $a=1,2$, it also suffices to supply the local equations at one place above every good rational prime
\[
                 p\equiv a\pmod 3,\qquad p\leq\max\{31,4\log B\}.
\]
The constant $31$ is optimal for this prime-selection bound with coefficient $4$.
\end{corollary}
\begin{proof}
If the product exceeds $B$, one prime does not divide $B$. The certificate lifts at its indicated place. For the second assertion put $\vartheta_a(x)=\sum_{p\leq x,\,p\equiv a\ (3)}\log p$. Bennett, Martin, O'Bryant and Rechnitzer give $|\vartheta_a(x)-x/2|\leq2.072\sqrt{x}$ up to $4\cdot10^{13}$ and $|\vartheta_a(x)-x/2|<x/(840\log x)$ from $8\cdot10^9$ onwards \cite[Theorems~1.2 and~1.9]{BMOR}. Their ranges overlap. Both give $\vartheta_a(x)>x/4$ throughout the corresponding ranges with $x\geq69$. For $31\leq x<69$ the following finite certificate uses only integer products. For each $31\leq n\leq68$ and $a=1,2$ form $P=\prod_{p\leq n,\,p\equiv a\ (3)}p$. All $76$ comparisons $P^4 4^{n+1}>11^{n+1}$ hold using the primes
\[
2,3,5,7,11,13,17,19,23,29,31,37,41,43,47,53,59,61,67.
\]
As $e<11/4$, this covers $n\leq x<n+1$. At $x=\max\{31,4\log B\}$ we have $\vartheta_a(x)>\log B$, so at least one prime counted is prime to $B$. For $B=7\cdot13\cdot19$, $4\log B<31$ and the first eligible prime in class $1$ is $31$.
\end{proof}

\subsection{An exact finite table from a marked class}
\begin{theorem}[Computing the good-reduction minima]\label{theorem-p1-compute-minima}
Let $A$ be an abelian fourfold given by equations over a number field $L\subset\C$. Give equations for a good model and its embedding by a known power $H^m$ of an extending ample line bundle. Supply a finite simplicial complex $K_0$, a specified semialgebraic homeomorphism $h_0:|K_0|\longrightarrow A(\C)$ over the real algebraic numbers, a rational simplicial cocycle for $t\in H^4(A(\C),\Q(2))$ in this marking, and an integer $C\geq c_t$. Then a terminating algorithm returns the generic minimum for the cost bounding both degrees and the multiplier, an attaining pair over an explicitly computed finite extension, and the exact minima at all good reductions as the generic integer together with a finite table. The table can be indexed by primes of a finite defining field of the representative, preserving the chosen geometric places. Local representatives attaining its entries are computable. No running-time bound is asserted.
\end{theorem}
\begin{proof}
\emph{The bounded parameter schemes.} For a proposed positive surface degree bound $D$ in the polarization $H$, set $E=m^2D$ and $u=(E(E+1)/2)^2$. The defining ideal of a geometrically integral surface of embedding degree $e\leq E$ has regularity at most $u$ by Hoa \cite[Theorem~0.2]{Hoa}: its reduced graded coordinate ring has Krull dimension three and arithmetic degree $e$. Its Hilbert polynomial $P$ equals the Hilbert function at $u,u+1,u+2$. Interpolate all quadratic polynomials from the three integer ranges $[0,\binom{N+u+j}{N}]$, $0\leq j\leq2$, where $N$ is the ambient projective dimension. Keep those with leading coefficient $e/2$ and $e/m^2\in\{1,\ldots,D\}$. Test admissibility by the Gotzmann expansion and construct the usual Grassmannian Hilbert equations over $\Z$ for each admissible polynomial \cite[\S4, Theorem~4.4]{HS}. On the universal quotient impose that the generators of the given ambient ideal vanish in degrees at least the regularity bound of the universal saturated ideal: equivalently impose that their monomial multiples in a sufficiently high fixed degree belong to its Grassmannian ideal piece. A common degree is obtained by taking the maximum of the degrees of the generators and the Gotzmann number. The vanishing conditions are linear in those multiples and polynomial in the quotient charts. The projective parameter schemes here are the fixed-polynomial Quot schemes for $\mathcal O_A$ (FGA \cite[Expos\'e~221, Theorem~3.2 and Proposition~3.8]{FGA}). This gives the relative Hilbert schemes, their universal subschemes and all the affine equations required by Proposition~\ref{proposition-p1-certificate}.

Form all products of these schemes for weighted lists of positive degrees whose weighted sum is at most $D$, including the empty list. Their disjoint union $Q_D$ parametrizes every effective surface cycle of degree at most $D$ in every geometric fibre, by listing its integral supports with multiplicity. A boundary point still supplies the top-dimensional fundamental cycles of its universal fibres, with their generic lengths. Their total degree is the leading Hilbert coefficient with its factor $2/m^2$. For $D=0$ only the empty list is needed. On a fixed fibre compute absolute irreducible components, form their intersection graph and choose an algebraic point on each connected component. These are effective field and polynomial operations, including finding a point by enumeration over finite extensions. Compute the reduced top-dimensional supports and their generic lengths at these points. Lemma~\ref{lemma-p1-parameters} shows that the resulting finite list $(Z_j,d_j)$ contains every bounded class and its degree $d_j$, including the empty cycle. Use the pair space $Q_D\times Q_D$ in the arithmetic certificate.

\emph{The characteristic-zero minimum.} Apply this construction with $D=C$. Simultaneously semialgebraically triangulate the complex variety, the selected reduced supports, their singular loci, and the images under $h_0$ of the initial closed simplices \cite[Theorem~4.5]{Basu}. Projective coordinates can be made compact affine real coordinates by $[z]\mapsto zz^*/(z^*z)$. Each open new simplex is carried into a unique open old simplex. Send each new vertex to any vertex of its old carrier. This simplicial map is homotopic to the comparison with the old triangulation by straight-line homotopy inside each carrier closure, and so pulls the given cocycle to the correct class. On the top open simplices of each reduced support, compute the complex orientation by testing the Jacobian sign in a smooth complex coordinate chart at a differentiability point of full rank. Such points exist on a dense open by semialgebraic stratification, and real quantifier elimination decides the derivative and sign tests. The singular set has real codimension at least two. Adding the oriented simplices with the computed multiplicities gives the fundamental chain of each cycle. The same construction gives the fundamental class of $A(\C)$. Rational simplicial linear algebra compares $[Z_i]-[Z_j]$ with $M(t\frown[A])$ in homology for every $i,j$ and $1\leq M\leq C$. Minimize $\max(M,d_i,d_j)$ among the successes. Exhaustiveness and the input bound yield the exact $C_0=c_t$ and equations for an attaining pair.

\emph{An equality test over a finite field.} On a good abelian fourfold $A_v/\mathbb F_q$, point counts determine the characteristic polynomial of Frobenius on $H^1$. For instance the zeta function has numerator and denominator degrees $128$ each, since $b_j=\binom{8}{j}$, and the first $256$ counts determine it by rational reconstruction. Weights isolate $H^1$. Compute the degree-$70$ polynomial of the fourth exterior power divided eigenvalue by eigenvalue by $q^2$. Count its roots of unity with multiplicity, obtaining $r$. Testing the cyclotomic polynomials through order $9800$ suffices since $\varphi(k)^2\geq k/2$. Frobenius is semisimple on $H^1$ of an abelian variety \cite[\S2]{Tate66WO}, hence also on its exterior powers. Thus $r$ is the dimension of the subspace $V$ fixed by some power of twisted Frobenius. The Poincar\'e pairing on $H^4(2)$ is nondegenerate on $V$ because an eigenvalue can pair only with its reciprocal, and roots of unity are closed under inversion.

Enumerate integral surfaces over all finite extensions and retain whole finite prefixes until their intersection matrix has rank $r$. Proper and improper intersection numbers on this smooth projective fourfold are computable \cite[Lemma~8.7, Remark~8.9 and Theorem~8.36]{PTvL}. The Tate conjecture, a theorem for abelian varieties over finite fields \cite[Theorem~3.1]{MilneHTS}, makes the classes of cycles defined over finite extensions span $V$, so the rank test terminates. Choose $r$ independent classes $\beta_i$ in this prefix by row reduction; their Gram matrix is nonsingular, by nondegeneracy on $V$. For actual rational cycles the vector of rational intersection numbers with all $\beta_i$ decides equality of cohomology classes. The same test works at every allowable $\ell$: their Gram determinant stays nonzero, the polynomial and $r$ are unchanged, and every cycle is defined over a finite extension. This construction never asks whether an arbitrary $\ell$-adic vector is rational. For a target presented by an actual rational cycle, compute its intersection vector, form the list for $Q_C$, and repeat the preceding finite minimization with these vectors in place of simplicial classes.

\emph{The finite output.} Take a finite defining extension for the selected generic pair and its parameter point. Recover its specialization at each indicated prime effectively, for example by normalizing the homogeneous coordinates of its projective Hilbert point in the local discrete valuation ring and reducing them. The special fibre of the universal family has the required fundamental cycle. Properness, degree preservation and specialization give local cost at most $C_0$ everywhere on the chosen good model. If $C_0=1$ equality is immediate. Otherwise compute the exceptional element of Proposition~\ref{proposition-p1-certificate} for $D=C_0-1$. Outside its finitely many excluded primes, any smaller cost would lift with both its multiplier and its degrees and contradict the generic minimum. Factor the exceptional ideal and apply the finite-field algorithm with bound $C_0$ at the remaining good primes. Enlarging the field through a normal closure, if needed, gives a table for every branch over a prime of the initial field; minimizing its finitely many entries gives the convention allowing the branch to vary. This proves the claimed termination and the asserted equalities.
\end{proof}

\section{When a single special fibre determines a Weil family}
A point of a positive-dimensional base need not control a flat class on that base. In a family with an imaginary quadratic action there are two ways for one fibre to suffice. One uses the deformation of a cycle. The other uses the size of the Galois orbit of a CM point.

Let a labelled order in an imaginary quadratic field $K$ act on a polarized abelian scheme of dimension $2n$, with Rosati involution given by complex conjugation. Assume signature $(n,n)$ in characteristic zero: each of the two embeddings of $K$ occurs $n$ times on the tangent space. The two extreme summands of the $K$-eigenspace decomposition of the middle exterior power of $H^1$ span the rational plane $W$ of Weil classes. They have Hodge type $(n,n)$. By a detector we mean a reduced irreducible $n$-fold in the fibre whose class has nonzero projection to this plane. In positive characteristic the same definition uses the labelled action on $\ell$-adic cohomology, $\ell$ different from the characteristic.

\begin{lemma}[The detector locus]\label{lemma-p1-detector-base}
On a noetherian base with an invertible auxiliary prime $\ell$, the locus $\mathcal D_D$ of geometric fibres with a detector of degree at most $D$ is the image of an open and closed part of a projective cycle parameter space. It is closed and is defined over the field of the labelled family. On a complex fibre a detector makes every Weil class algebraic.
\end{lemma}
\begin{proof}
Choose an element $a$ of the order for which $r=a/\bar a$ is not a root of unity. Such an element exists: the ratios $(m+u)/(m+\bar u)$, for a fixed nonreal order element $u$ and positive integers $m$, are all distinct, whereas $K$ has finitely many roots of unity. On the summand with $j$ factors from the first embedding, $a^*+\bar a^*$ has eigenvalue
\[
 b_j=a^j\bar a^{2n-j}+\bar a^j a^{2n-j}.
\]
These integers are the same for $j$ and $2n-j$. After division by $(a\bar a)^n$ they are $r^{j-n}+r^{n-j}$. Equality for two indices in $[0,n]$ would force the two corresponding powers to be equal or inverse, which forces the indices to be equal. Put $P(X)=\prod_{j=1}^n(X-b_j)$. Then $e=P(a^*+\bar a^*)/P(b_0)$ acts as the identity on $W$ and as zero on all other summands. The same calculation holds on special fibres by smooth proper base change. The correspondence $e$ is defined over the field of the labelled action.

Take the single-cycle parameter space of Lemma~\ref{lemma-p1-parameters}. The nonvanishing locus of the projected universal class is a union of connected components, hence open and closed. It is defined over the base, and its image is closed by properness. If an effective sum has nonzero projection then at least one integral component has nonzero projection, with no greater degree. This identifies the image with $\mathcal D_D$. On a complex fibre, $w=e[Z]\ne0$ and $a^*w$ are both rational algebraic classes. The conjugate eigenvalues $a^{2n},\bar a^{2n}$ are nonreal, so $a^*$ has no rational eigenline on $W$. These two classes therefore span it.
\end{proof}

\begin{proposition}[A relatively flat point]\label{proposition-p1-relative-detector}
Suppose the base of Lemma~\ref{lemma-p1-detector-base} is integral and the cycle parameter space is flat over the base at a detector point. Every geometric fibre then has a detector of at most the same degree.
\end{proposition}
\begin{proof}
The open and closed detecting part in Lemma~\ref{lemma-p1-detector-base} has an open flat locus since the parameter map is of finite presentation. On that locus the morphism is open \cite[IV$_3$, Theorem~11.1.1]{EGAIV}; see also \cite[Tag 01UA]{Stacks}. Its nonempty image is dense in the integral base. The image of the full detecting part is closed, so it contains the base.\end{proof}

\begin{example}\label{example-p1-relative-obstruction}
An integral base over a number ring and a flat horizontal parameter space over that ring can still fail the relative hypothesis of Proposition~\ref{proposition-p1-relative-detector}. The closed subscheme $x=0$ of $\mathbf A^1_{\Z}$ is flat over $\Z$. For each prime $p$, intersect it with the section $x=p$. The intersection is $\operatorname{Spec}\mathbf F_p$, so the special intersection at $p$ has no horizontal generization along the given section. The prime can be arbitrarily large while the ambient horizontal subscheme stays fixed.
\end{example}

\subsection{Size of a Galois orbit}
For this application let $S/F$ be a geometrically connected fine unitary Shimura component over a number field, with the polarization and labelled order action over $F$. Suppose its adjoint group is $\Q$-simple, with all absolute simple factors of type $A$. Call a CM point \emph{relative Weyl} if its Mumford--Tate torus maps onto a maximal torus of the adjoint group and the Galois action on the roots contains the full Weyl group. This concerns the unitary datum. Fix a projective embedding of a compactification and measure a reduced closed set by the sum of degrees of the closures of \emph{all} its geometric components. Choose $H\geq1$ at least this sum for $\mathcal D_D$. Bounds on just the top-dimensional components allow arbitrarily many extra isolated points.

\begin{proposition}[A Galois orbit after Chai and Oort]\label{proposition-p1-orbit-detection}
There is a function $B_S(H)$ of the embedded base and $H$ such that a proper $\mathcal D_D$ contains at most $B_S(H)$ relative-Weyl points. Thus a relative-Weyl point $x\in\mathcal D_D$ with $[F(x):F]>B_S(H)$ forces a detector of degree at most $D$ on every fibre. On a curve one may take $B_S(H)=H$.
\end{proposition}
\begin{proof}
The argument follows the full-rank subgroup calculation of Chai and Oort \cite[Definitions~5.3--5.4, Lemma~6.3]{ChaiOort}. A special subvariety through a relative-Weyl point has adjoint image containing its maximal torus. The root spaces of this connected reductive subgroup give a subset of the ambient roots stable under the torus Galois action. In an absolute type-$A$ factor the Weyl group acts transitively on all roots. Since Galois permutes the factors transitively, that subset is empty or consists of all roots. In the first case the adjoint image is a torus and the domain is a point. In the second the image has the whole adjoint Lie algebra and the same connected domain. A relative-Weyl point in a proper closed set thus lies on no positive-dimensional special subvariety of that set.

Andr\'e--Oort for powers of $S$ \cite[Theorem~1.1]{PSTFull} and Scanlon's automatic uniformity theorem \cite[Definition~2.2 and Theorem~4.2]{Scanlon} make the closures of the special points of members of any algebraic family of closed sets a bounded family. Sets of total degree at most $H$ belong to finitely many Chow families: the dimensions and degrees of the irreducible components take finitely many values, one can parametrize the unions by finite products, and one then restricts from the compactification to $S$. There is a uniform bound on the number of isolated points of a member of a bounded family, for example by the number of geometric components in its fibres. The positive-dimensional components of the special-point closure are special by Andr\'e--Oort. The relative-Weyl points must therefore be isolated in this closure. Since $\mathcal D_D$ is defined over $F$ by Lemma~\ref{lemma-p1-detector-base}, it contains the whole $F$-orbit of any one of its points. Conjugation preserves the relative-Weyl property (equivalently use conjugation of special subvarieties). This proves both assertions. On a curve a proper reduced locus of total degree at most $H$ has at most $H$ geometric points.
\end{proof}

\subsection{An effective discriminant test}
For a numerical version use the Baily--Borel canonical polarization on a fixed neat-level Shimura variety and measure the detector locus by
\[
 H\ \geq\ \sum_{C}\max\{1,\lceil\deg_{\rm BB}\overline C\rceil\}.
\]
The sum runs through its distinct geometric irreducible components, and the bar denotes closure in the Baily--Borel compactification. Let $F$ contain the reflex field as well as a field of definition of the family and component. Write $d=[F:\Q]$, $s=\dim S>0$. For a special point $x$ let $L_x$ be the splitting field of its torus in the adjoint group. Fix $0<\delta\leq 1/2$. By the extended Riemann hypothesis, proved for the Dedekind zeta function of every number field \cite[Theorem~1.1]{OpenAIERH}, $\zeta_{L_x}(z)\ne0$ for $\Re z>1-\delta$, $z\ne1$; the constants are smallest for $\delta=1/2$.

\begin{corollary}[After Jaswal]\label{corollary-p1-jaswal-forcing}
Let the fixed datum, neat product level, faithful representation and chosen component representatives be as in Jaswal's effective Andr\'e--Oort theorem \cite[Theorem~1.1(ii)]{Jaswal}, and let $c(\delta,h,d')$ denote its computable discriminant bound. Then a relative-Weyl point $x$ with a detector of degree $\leq D$ forces $\mathcal D_D=S$ if
\[
 |\operatorname{disc} L_x|>
 \max_{1\leq e\leq H}
 c\bigl(\delta,\lfloor H/e\rfloor,de\bigr).
\]
One may increase $c$ to its running maximum in the two integer arguments. In Jaswal's general constant one can take, for every $\varepsilon>0$,
\[
 c(\delta,h,d')\leq C_\varepsilon
 (d')^{2^s/\mu+\varepsilon}h^{3\cdot4^s/\mu+\varepsilon},
 \qquad
 \mu=\frac{1}{16t_\rho s_\rho n_T(n_T-1)}.
\]
Here $C_\varepsilon$ and the positive constants $t_\rho,s_\rho,n_T$ are those of the cited theorem and its Table~1 for the adjoint datum. For fixed $d$, the resulting upper threshold is at most $C_\varepsilon d^{2^s/\mu+\varepsilon}H^{3\cdot4^s/\mu+\varepsilon}$.
\end{corollary}
\begin{proof}
Suppose the locus is proper and choose a geometric component $C$ containing $x$. If it has $e$ conjugates over $F$, its field of definition has degree $de$ over $\Q$; indeed the stabilizer of its ideal in the absolute Galois group fixes that field, over which the reduced subvariety descends. Every conjugate has the same degree, so its rounded degree is at most $\lfloor H/e\rfloor$. The root argument of Proposition~\ref{proposition-p1-orbit-detection} makes $x$ a maximal special subvariety of $C$, including when $C$ itself is a point. Apply the stated bound of \cite[Theorem~1.1(ii)]{Jaswal} to this geometrically irreducible $C$. Substitution of $h\le H/e$, $d'=de$ into the polynomial bound proves the last assertion, since $2^s\le3\cdot4^s$.\end{proof}

The degree $D$ of a cycle in a fibre and the degree of its locus in the base play different roles. Having points of unbounded discriminant and a detector at every one of them leaves their dependence on one another undetermined. A certified reduction at $x$ can establish membership in $\mathcal D_D$: apply Proposition~\ref{proposition-p1-certificate} to the single-cycle parameter and follow the nonvanishing of the projector of Lemma~\ref{lemma-p1-detector-base}. For its fixed arithmetic model the same certificate works for every allowable auxiliary prime. Conjugating a lift changes the cycle with the branch.

\subsection{The full Weyl point and its ordinary reductions}
We next determine which ordinary reductions can occur in this orbit test. Let $m=2n\ge4$. Call a balanced $K$-Weil CM point \emph{full relative-Weyl} if its adjoint Mumford--Tate torus is maximal and Galois acts on the roots of type $A_{m-1}$ through the full natural group $S_m\times\{\pm1\}$. This specifies the action and its embedding. Put $N=2m!$.

\begin{proposition}[Ordinary reductions of full relative-Weyl points]\label{proposition-p1-weyl-ordinary}
The rational geometric endomorphism algebra of this CM variety is a field $E$ of degree $2m$ with subfields precisely $\Q,K,E^+,E$. Its normal closure $L$ is the splitting field of the adjoint torus. At every ordinary good geometric reduction the geometric rational endomorphism algebra is again $E$. If the reduction is defined over $\mathbf F_q$, its $q$-Frobenius generates $E$ and
\[
 |\operatorname{disc}L|\mid |\operatorname{disc}E|^{N/4},\qquad
 q\ge\tfrac14 |\operatorname{disc}L|^{4/(m(2m-1)N)} .
\]
\end{proposition}
\begin{proof}
Write $\nu$ for the similitude character. On a $K$-eigenspace the standard weights are $\nu/2+u_j$ with $\sum_j u_j=0$, and on its conjugate they are $\nu/2-u_j$. Indeed the ratios of the standard weights give the roots, their sum is $n\nu$ by balanced determinant, and the polarization pairs conjugate weights to $\nu$. The balance relation follows also by evaluation on the Hodge cocharacter and its Galois conjugates, which generate the Mumford--Tate torus. The roots and the rational character $\nu$ span the rational character space of this torus, because the faithful standard representation has precisely these weights. The full and adjoint torus thus have the same splitting field. The $2m$ weights are distinct and transitive under $(s,\epsilon)u_j=\epsilon u_{s(j)}$. Their stabilizer is $S_{m-1}\times1$. The commutant descends from the multiplicity-one diagonal algebra to the field $E=L^{S_{m-1}\times1}$. A rational Hodge endomorphism of $H_1$ becomes a homomorphism of complex tori on clearing its denominators, so this is the geometric rational endomorphism algebra. Complex conjugation negates each $u_j$ because the polarized CM torus modulo its real scalars is compact. Thus $E$ is CM. The given $K$ is the fixed field of $S_m\times1$, and the kernel of the permutation action on signed letters is trivial, so $L$ is the normal closure. To see the subfield list, project a subgroup containing $S_{m-1}\times1$ to $S_m$. The point stabilizer is maximal. A subgroup projecting onto $S_m$ either contains the sign-flipping central involution or is the graph of a homomorphism $S_m\to C_2$ trivial on $S_{m-1}$. Only the trivial homomorphism qualifies. A subgroup projecting to the stabilizer is that stabilizer times a subgroup of $C_2$.

The injected algebra $E$ acts with rank one on the special rational Tate module for $\ell\nmid q$, by proper smooth base change. Over an extension $\mathbf F_Q$ on which all geometric endomorphisms are defined, Frobenius commutes with $E$. Its commutant on that module has dimension $2m$, so in the geometric endomorphism algebra the commutant is exactly $E$. Enlarge $Q$ so that the balanced determinant plane, Tate twisted, is fixed pointwise. This is possible because it consists of absolute Hodge classes and a finite extension fixes their $\ell$-adic realizations \cite[Proposition~2.9(b) and Main Theorem~2.11]{DeligneAH82WO}. Consequently the $Q$-Frobenius $\pi_Q\in E$ satisfies $N_{E/K}\pi_Q=Q^n$. Also $\pi_Q\bar\pi_Q=Q$. If $\pi_Q\in E^+$ or $K$, the corresponding equality $\pi_Q^2=Q$ or $\pi_Q^m=Q^n$ would give slope $1/2$, impossible in an ordinary fibre. The list of fields gives $\Q(\pi_Q)=E$. All geometric endomorphisms commute with $\pi_Q$, hence with $E$, and therefore lie in $E$. In particular the original $\pi_q$ belongs to $E$ and generates it since a positive power already generates it. The resulting endomorphism field proves simplicity before and after ordinary reduction.

On the signed letters, a nontrivial permutation moves at least four elements. On any subgroup $J$, Burnside averaging bounds the codimension of the invariants in the permutation module $V$ below by $4(1-1/|J|)$. In the regular representation this codimension is $N(1-1/|J|)$. Apply this termwise to each lower-numbering ramification subgroup in the Artin conductor formula with its nonnegative weight. The permutation and regular representations have conductors $|\operatorname{disc}E|$ and $|\operatorname{disc}L|$ by the conductor--discriminant formula \cite[\S3C, (3-5)--(3-7)]{JonesRoberts14WO}. This proves divisibility at every prime, including the wild primes. Finally all $2m$ conjugates of $\pi_q$ have absolute value $\sqrt q$. The Vandermonde formula bounds the discriminant of their power basis by $(2\sqrt q)^{2m(2m-1)}$; the field discriminant divides this integer. Combining the inequalities gives the result.
\end{proof}

For the fourfold the exponent of $|\operatorname{disc}L|$ in the lower bound for $q$ is $1/336$. For the eightfold it is $1/2419200$. In particular a fixed ordinary geometric isogeny class can supply only one such field $L$: its geometric endomorphism field is invariant under isogeny and determines its normal closure.

\subsection{How two arithmetic bounds determine the sharper exponents}
The following numerical reduction separates the geometric operation on the parameter locus from the input about CM heights. It gives closed constants even when bounds for these inputs are specified as parameters.

\begin{proposition}[A cut bound and a CM orbit estimate]\label{proposition-p1-sharp-orbit}
Let $S_0$ be a connected balanced unitary family of dimension $s=n^2$ with $m=2n\ge4$, over a fixed number field $F$, and let $x$ be full relative-Weyl. Put $R=|\operatorname{disc} Z(\operatorname{End}A_x)|$. Suppose a finite $F$-map to its adjoint family has at most $h$ points in each fibre. Write $y$ for the image of $x$ and $O=[F(y):F]$. Give positive constants $a,b,c,k$ with $b,c\ge1$ and a nonnegative real number $u$. Assume the following two estimates hold:
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $[F(x):F]\ge a R^{1/(2m)}/\log R$;
\item whenever $x$ belongs to a proper $F$-closed detector locus of rounded degree $H\ge1$, its image lies in an $F$-irreducible proper locus of degree at most $H$. From each positive-dimensional locus in this procedure, of degree $d$, a proper $F$-closed locus through $y$ of strictly smaller dimension can be chosen with degree at most $b\ell^k d^2$, for the same $\ell\le c(1+\log O)^u$ throughout.
\end{enumerate}
Put $q_0=2^{s-1}$, $v=uk(q_0-1)$, $J=(bc^k)^{q_0-1}H^{q_0}$, $K_0=2\max(1,v)$ and
\[
 V=\max\{1,\,1+2\log J+2v\log K_0\},\qquad
 P=J(1+V)^v,\qquad X=\max\{e,4mhP/(ae)\}.
\]
If the locus is proper, then
\[
 R\le\left(\tfrac{4mh}{a}P\log X\right)^{2m},\qquad
 |\operatorname{disc}L|\le
 \left(\tfrac{4mh}{a}P\log X\right)^{mN/2}.
\]
For fixed inputs and $m=4,8$ the last bound grows respectively as $H^{768+o(1)}$ and $H^{10\,569\,646\,080+o(1)}$ as $H\to\infty$.
\end{proposition}
\begin{proof}
An $F$-closed zero-dimensional reduced locus through $y$ has degree at least $O$. At most $s-1$ cuts are needed. Iteration of $d\mapsto b\ell^kd^2$ gives $O\le J(1+\log O)^v$. Write $w=\log O$. For $v>0$, $\log(1+w)\le(1+w)/K_0 +\log K_0-1$ follows from the tangent to the logarithm at $K_0$. As $v/K_0\le1/2$, this gives $w\le1+2\log J+2v\log K_0$. For $v=0$ we have $w\le\log J$. Substitution gives $O\le P$ in both cases. The first input and the finite fibre give $R^{1/(2m)}\le(hP/a)\log R$. Using $\log R\le(4m/e)R^{1/(4m)}$ yields $R\le X^{4m}$. Substitute $\log R\le4m\log X$ in the preceding inequality. Since $|\operatorname{disc}E|\le R$, Proposition~\ref{proposition-p1-weyl-ordinary} gives the splitting-field bound. The exponent is $2^{m^2/4-1}m(2m!)/2$, since $V$ is logarithmic in $H$.
\end{proof}
The cut and height bounds in this proposition are explicit hypotheses. A theorem bounding just the discriminant of a maximal special point does not supply the cut bound for its actual orbit. In particular Corollary~\ref{corollary-p1-jaswal-forcing} alone does not give these sharper exponents. For a concrete arithmetic use one must certify the two estimates, their constants, the finite-cover degree, and a detector at a point exceeding the resulting threshold.

\begin{corollary}[The full relative-Weyl discriminant test]\label{corollary-p1-full-effective}
In Proposition~\ref{proposition-p1-sharp-orbit}, suppose the fine-to-adjoint map is finite over $F$, pulls back the adjoint Baily--Borel bundle to the fine one, and the adjoint datum, faithful integral representation, level and component satisfy condition $(\mathrm{Lv}')$ of Jaswal \cite[\S2.3 and Theorem~6.3]{Jaswal}. Take the displayed identity connected component in that theorem, or use its fixed translated datum. Use its orbit and Hecke results \cite[Corollary~3.4, Lemma~5.2(c), proof of Theorem~6.3, and Proposition~6.8]{Jaswal}, and let $0<\delta\le1/2$; by the extended Riemann hypothesis the half-plane $\Re z>1-\delta$ contains no zeros of $\zeta_E$ or $\zeta_L$. Write $d=[F:\Q]$. The constants in Proposition~\ref{proposition-p1-sharp-orbit} can then be taken as follows. In the notation of Jaswal's Table~1, Corollary~3.4 and \S6.2, put
\[
 b=\max(1,c_B),\quad k=k_1d+3f,\quad u=1/\delta,\quad
 U=1+\max(0,\log(d/C_*)),\quad T=U/\mu .
\]
With $\kappa=(2-\delta)/(\delta(1+\delta))$ put
\[
 c=\max\{1,(64\kappa T)^{1/\delta},(T+1)^2,(48n_T)^2,4C_0,
        64n_T^2(\max(e^2/B',U)+2)^2\}.
\]
For the lower bound put $t_m=\binom{m}{m/2}$. One may use
\begin{align*}
 A_m&=3\cdot2^{m-2}/t_m,&
 B_m&=A_m/\delta+4m(2^m/t_m-1),\\
 C_m&=241(em)^{2m}m^5,& s_m&=2\cdot3^{4m^2},\\
 W&=A_m+m/2+(B_m+3m/2+1)/\log3,&
 a&=(d\,s_m C_m W)^{-1}.
\end{align*}
In particular the right-hand side for $|\operatorname{disc}L|$ in Proposition~\ref{proposition-p1-sharp-orbit} is a threshold above which a detector at $x$ forces the whole family to admit detectors of that degree. At a component of Theorem~\ref{theorem-p1-theta-degree} meeting these level hypotheses one can insert $H=H_g(D)$.
For the split Hermitian lattice $J=\left(\begin{smallmatrix}0&I_n\\I_n&0\end{smallmatrix}\right)$ on $\mathcal O_K^{2n}$, $K=\Q(i)$ or $\Q(\sqrt{-3})$, one can evaluate the field and covering constants. Take the similitude group $G^\sharp$ cut out by $\det_K(g)=\nu(g)^n$, its full stabilizer at $p\ne3$, and its subgroup congruent to $1$ modulo $3$ at $3$. For Jaswal's adjoint level of \cite[\S9.1, Lemma~9.2]{Jaswal}, the bounds are
\[
 F=\Q(\zeta_3),\qquad d=2,\qquad C_0=4,\qquad
 h=64\;(m=4),\quad h=32768\;(m=8).
\]
These numbers pertain to this specified split lattice and these levels.
\end{corollary}
\begin{proof}
Write $\alpha$ for Jaswal's torus level invariant and $\beta=\log|\operatorname{disc}L|$. Corollary~3.4 and Lemma~6.6 of \cite{Jaswal}, applied to a point and then restricting the Galois group to the compositum with $F$, give $O\ge C_*\alpha e^{\mu\beta}/d$. The invariant $\alpha$ is a product of factors at least one. Hence $\log\alpha\le U(1+\log O)$ and $\beta\le T(1+\log O)$. In the five terms of the prime bound in \cite[Proposition~6.8]{Jaswal} substitute these two inequalities and use $2\le1/\delta$. This gives a single eligible prime $\ell\le c(1+\log O)^{1/\delta}$ for the point.

The image of a proper fine locus has degree bounded by its total degree by the projection formula, and remains proper by finiteness and equality of the dimensions. Take the union $Z$ of the $F$-conjugates of a component through $y$. At any stage of positive dimension its components are Hodge generic: any positive-dimensional special subvariety containing this full relative-Weyl point is the whole component by Proposition~\ref{proposition-p1-orbit-detection}. At the fixed prime the level change $\pi$ in Step~1 of the proof of \cite[Theorem~6.3]{Jaswal} has degree at most $\ell^f$. The Hecke element at that level has correspondence degree at most $\ell^{k_1d+f}$ and an $F$-Galois conjugate of the chosen lift $\tilde y$ belongs to its Hecke image. These assertions use the reciprocity power bounded by $[FE_y:E_y]\le d$, with $E_y$ the reflex field of the point. The reduced $F$-conjugate union $\widetilde Z$ of a component above $Z$ through $\tilde y$ has degree at most $\ell^f\deg Z$. Intersect it with its Hecke image. This intersection contains $\tilde y$: it contains the conjugate by reciprocity and is defined over $F$. If it contained a component of $\widetilde Z$, Galois transitivity would give containment of their whole union in the Hecke image. The stability conclusion of Step~3 of that proof would give a larger special subvariety through $\tilde y$. Its finite image would be positive-dimensional, special, and contained in $Z$, which is impossible. The intersection therefore has smaller dimension. Its total degree is at most $c_B\ell^{k_1d+3f}(\deg Z)^2$ by \cite[Lemma~5.2(c) and (6.3)]{Jaswal}. Project the $F$-conjugates of one component through $\tilde y$ to the original level. This preserves the degree bound, the original point, its field, and the prime, so it proves the second input at every stage.

We prove the first input for the simple CM variety furnished by Proposition~\ref{proposition-p1-weyl-ordinary}. Let $D_E=|\operatorname{disc}E|$. For each CM type $\Phi$ of the maximal order, write $h_W(\Phi)=h_F(\Phi)+(m/2)\log\pi$, where $h_F$ is the stable height in \cite[\S2.3]{GR14}. Set $t=1/\log D_E$ and $\sigma=1+t$. For the zeros of the completed zeta function of $E$ the real logarithmic derivative gives
\[
 \sum_\rho\Re\frac1{\sigma-\rho}
 =\tfrac12\log D_E+\frac1\sigma+\frac1{\sigma-1}
   +\frac{\zeta_E'}{\zeta_E}(\sigma)+m(\psi(\sigma)-\log(2\pi))
 \le \tfrac32\log D_E .
\]
Here $1<\sigma<2$, the Euler product has nonpositive logarithmic derivative, and $1/\sigma+m(\psi(2)-\log(2\pi))<0$. For each zero write $r=1-\Re\rho\ge\delta$. The ratio of its real summands at $1$ and $\sigma$ is at most $(r+t)/r\le1+t/\delta$. The resulting positive sum at $1$ is bounded by $\tfrac32(\log D_E+1/\delta)$. Put $L_\chi(z)=\zeta_E(z)/\zeta_{E^+}(z)$ for the quadratic Hecke function. Its completed zeros are a submultiset. The functional equation and logarithmic derivative at $0,1$ give
\[
 -\frac{L_\chi'(0)}{L_\chi(0)}
 =\sum_{\rho_\chi}\Re\frac1{1-\rho_\chi}
 +\tfrac12\log(D_E/D_{E^+})+
 \tfrac m2(\psi(1/2)-\log\pi).
\]
These Hadamard identities with the completed archimedean factors are also derived in \cite[Lemma~4.2]{Wei}. By the averaged Colmez theorem \cite[Theorem~1.1]{YuanZhang}, the mean of $h_W$ is $-L_\chi'(0)/(2L_\chi(0))-\tfrac14\log(D_E/D_{E^+})$. The last gamma term is negative. Each of the $2^m$ summands exceeds $-4m$ by \cite[Corollary~8.4]{GR14}. The chosen balanced CM type selects one of the two signed embeddings over each letter, with $m/2$ positive signs. The Galois permutations give exactly $t_m$ choices, all of the same height by Galois invariance of the polarized stable height (and its dependence only on the maximal-order CM type). Isolate these $t_m$ summands in the average and subtract the positive height correction. This gives $h_F(\Phi)\le A_m\log D_E+B_m$.

Pass to a field $M$ defining the principally polarized fibre with all geometric endomorphisms. One may choose $[M:\Q]\le d s_m [F(x):F]$: add a full level-three basis and a cube root of unity, using the fine moduli scheme. The Galois action on the endomorphism lattice is finite, faithful upon reduction modulo three because the principal level-three congruence subgroup is torsion-free, and trivial modulo three because the full three-torsion is rational. Let $I=[\mathcal O_E:\operatorname{End}A]$, so $R=I^2D_E\ge3$. Saturating its period lattice $\Lambda$ to $\mathcal O_E\Lambda$ gives an isogeny of degree at most $I^{2m}$ to the maximal order. It is defined over $M$: the kernel is the sum over an integral basis $v$ of $\mathcal O_E$ of the images of $A[I]$ under the endomorphisms $Iv$. Thus the isogeny-height inequality \cite[\S2.3]{GR14} gives
\[
 h_F(A)\le (A_m+m/2)\log R+B_m .
\]

For completeness the discriminant in the period theorem is intrinsic. At each $p$ let $S_p$ be the $\Z_p$-algebra generated by the Galois action on the rational Tate module with its usual integral lattice. It lies in $\operatorname{End}(A)\otimes\Z_p$: it commutes with the endomorphism field, whose commutant on the rank-one $E_p$-module is itself, and its integral part is the multiplier ring of the lattice. Equivalently the integral commutant theorem gives this last equality once the elements commute with Galois. Faltings's endomorphism theorem and semisimplicity give $S_p\otimes\Q_p=E\otimes\Q_p$, by the double-centralizer theorem; see also \cite[Proposition~13.7]{GR23}. Hence $R$ divides the product over $p$ of the $p$-parts of the intrinsic discriminants of $S_p$. By Gaudron--R\'emond \cite[Notations~1.1--1.2, Theorems~1.5(2) and~1.8]{GR23} this product is at most
\[
 [C_m[M:\Q]\max\{1,\log[M:\Q],h_F(A)+3m/2\}]^{2m}.
\]
If $[M:\Q]\le R$, the maximum is bounded by $W\log R$ by the preceding height bound. If $[M:\Q]>R$, the inequality $[M:\Q]\ge R^{1/(2m)}/(C_mW\log R)$ is immediate. The comparison of $[M:\Q]$ with the fine orbit proves input (i). Proposition~\ref{proposition-p1-sharp-orbit} now gives the claimed threshold.
For the stated split model take the symplectic form $\operatorname{Tr}_{K/\Q}(\delta\bar v^tJw)$ for a purely imaginary generator $\delta$ of the inverse different. It is integral and perfect. The multiplier has kernel the simply connected special unitary group and section $a\mapsto\operatorname{diag}(aI_n,I_n)$. The rational section gives the conjugacy class of the balanced Hodge cocharacter, so the reflex field is $\Q$. By strong approximation for the isotropic derived group the component set is the multiplier quotient $\Q_{>0}^{\times}\backslash\mathbf A_f^\times/((1+3\mathbf Z_3)\prod_{p\ne3}\mathbf Z_p^\times)$, of order two. Reciprocity acts by the cyclotomic character modulo three, giving the asserted field; this is also the component map to the Siegel level-three variety \cite[Theorem~5.17 and \S13]{MilneSV}.

Away from $2,3$, the group splits etale-locally as $\{(A,t):\det A=t^n\}$. Its adjoint quotient has the reductive integral model of type $A_{m-1}$, acting on the traceless endomorphism lattice. At these primes $m$ is a unit, so this is the usual faithful adjoint embedding (after etale splitting it is conjugation by $\mathrm{PGL}_m$ on $\mathfrak {sl}_m$). Take its integral points there and the image of the original stabilizer at $2,3$. The level at $3$ acts trivially modulo three on the Lie lattice, whence it is neat and satisfies $(\mathrm{Lv}')$. This gives the displayed cutoff and the finite etale component map preserving the canonical bundle by \cite[Lemma~9.2 and Proposition~9.3(a),(c)]{Jaswal}. To evaluate its degree use \cite[Corollary~C.8]{Jaswal}. The centre's character group is $(\mathbf Z e_1+\mathbf Z e_2)/\mathbf Z n(e_1-e_2)$, with conjugation interchanging $e_1,e_2$. Its free quotient is trivial as Galois module of rank one, and its torsion is cyclic of order $n$, acted on by inversion. In Jaswal's notation $L_1=\Q$, $m_Z=n$, $r_Z=q=1$; $L_0=\Q$ for $n=2$ and $L_0=K$ for $n=4$. Both fields have class number one. The connected centre is the scalar torus, whose compact stabilizer index is $\iota=2$ from level three. Substituting $|\mathcal S|=2$ in that corollary gives $2n^{\log_2[L_0:\Q]+[L_0:\Q]+4}$, as asserted.
\end{proof}
The extended Riemann hypothesis for every number field \cite[Theorem~1.1]{OpenAIERH} gives the half-plane hypotheses with $\delta=1/2$, which gives the smallest constants. Jaswal's own statement uses the earlier zero-free half-planes of Cureton and Thorner \cite[Theorem~1.1]{CuretonThorner} and of Hu \cite[Theorem~1.2]{Hu}, with $\delta=1/32$ and $1/8$. The Riemann hypothesis for Dirichlet characters alone would not suffice here: the full relative-Weyl field has the nonabelian Galois group $S_m\times C_2$.

\subsection{A small detector that does not deform}
At a product of abelian varieties the presence of cycles can be checked in coordinates. The same coordinates exhibit the obstruction to relative flatness.
\begin{proposition}[The coordinate detector on a doubled abelian variety]
\label{proposition-p1-doubling-nonflat}
Let $B$ be a principally polarized abelian variety of dimension
$n\geq2$ over an algebraically closed field $k$ of characteristic
zero or characteristic $p\nmid6$.  Put
\[
 A=B_x\times B_y,\qquad I(x,y)=(-y,x),
 \qquad Z=\{0\}\times B_y,
\]
and give $A$ the product principal polarization.
Choose compatible level-three data and let $s$ be the
corresponding point of the smooth Gaussian unitary moduli
scheme of signature $(n,n)$ and hyperbolic type $U^n$.
The cycle $Z$ has degree $n!$ and nonzero Weil projection.
Let $\mathcal H\to S$ be the relative Hilbert scheme for the
Hilbert polynomial of $Z$, using a fixed relatively very ample
power of the polarization, and let $h=[Z]$.
Then
\[
 \dim T_h\mathcal H=n+\frac{n(n+1)}2,
 \qquad
 \mathcal H_s\text{ is smooth of dimension }n\text{ at }h,
 \qquad \dim S=n^2.
\]
The image of $T_h\mathcal H\to T_sS$ has codimension
$n(n-1)/2$.  In particular $\mathcal H\to S$ is not flat at
$h$.  The same holds for the detecting union of Hilbert
components containing $h$.
\end{proposition}

\begin{proof}
We first check the lattice type in characteristic zero.
Choose a symplectic basis $e_j,f_j$ for the principal lattice
of $B$, with $E_B(e_j,f_l)=\delta_{jl}$.  With $E_B(e_j,f_l)=\delta_{jl}$ as above, use on the product the Hermitian form conjugate-linear in the first variable,
\[
 h(v,w)=E_A(v,Iw)+iE_A(v,w).
\]
The vectors $a_j=(e_j,0)$ and $b_j=(0,-f_j)$ are a basis over
$\Z[I]$: together with their $I$-multiples they are a
$\Z$-basis of the product lattice.  Their pairings are
$h(a_j,a_l)=h(b_j,b_l)=0$ and
$h(a_j,b_l)=h(b_l,a_j)=\delta_{jl}$.
Thus the Hermitian lattice is $U^n$.  The $i$ and $-i$
eigenspaces of $I$ on the tangent space each have dimension
$n$, so the signature is $(n,n)$.  In positive characteristic
one may lift the principally polarized $B$ and its prime-to-$p$
level data locally to characteristic zero; smoothness of the
Siegel moduli scheme gives this lift.  The doubled construction
therefore has the same prescribed integral type.

Restriction of the polarization to $Z$ is the principal
polarization on $B$, so $\deg Z=\theta_B^n=n!$ by
Riemann--Roch.  For the Weil projection write
$H^1(A)=V_x\oplus V_y$.  After adjoining $i$, projection from
$V_x$ to either $I$-eigenspace is an isomorphism onto that
eigenspace.  The class of $Z$ is a nonzero top exterior form
on $V_x$, and both of its determinant projections are therefore
nonzero.  This argument is valid in Betti cohomology and in
$\ell$-adic cohomology for any auxiliary $\ell\ne p$.
It proves the detector assertion without an ordinary-reduction
hypothesis.

The normal bundle of $Z$ in $A$ is
$\mathcal O_B\otimes\operatorname{Lie}(B_x)$.  Consequently
$h^0(N_{Z/A})=n$ and $h^1(N_{Z/A})=n^2$.
The translation orbit $A/Z$ is an $n$-dimensional closed family
in the Hilbert fibre, and its tangent space is exactly
$H^0(N_{Z/A})$.  Since this is also the Hilbert tangent space,
the local dimension and embedding dimension of the fibre at
$h$ are both $n$.  The fibre is regular, hence smooth over the
algebraically closed field at $h$.

For completeness, the relative tangent sequence is
\begin{equation}
 \label{eq:doubling-hilbert-tangent}
 0\longrightarrow H^0(N_{Z/A})
 \longrightarrow T_h\mathcal H
 \longrightarrow T_sS
 \xrightarrow{\mathrm{ob}} H^1(N_{Z/A}).
\end{equation}
It can be seen directly on an affine cover of $Z$.
Local lifts of its equations in a first-order deformation of
$A$ exist because the embedding is regular.  Their differences
on overlaps form the normal projection of the ambient
Kodaira--Spencer cocycle.  Its class is the obstruction
$\mathrm{ob}$; it vanishes exactly when the local lifts glue,
and the choices of a gluing differ by a global normal section.
This proves exactness and identifies the last map.  This is
also the embedded form of the deformation sequence in
\cite[Tag~0E3S]{Stacks}.

Use the principal polarization to identify the tangent space
to the Siegel moduli scheme with symmetric $2n$-by-$2n$
matrices.  This is the Kodaira--Spencer description, valid in
positive characteristic as well; see
\cite[Lemma~12(1), pp.~165--166; \S IV.6,
pp.~178--181]{KoblitzDeformation}.
In the two factor blocks the Gaussian action has matrix
\[
 J=\begin{pmatrix}0&-1_n\\1_n&0\end{pmatrix}.
\]
The unitary tangent vectors are the symmetric matrices fixed
by $M\mapsto JMJ^{\mathsf t}$.  Explicitly they are
\[
 M=\begin{pmatrix}U&V\\-V&U\end{pmatrix},
 \qquad U^{\mathsf t}=U,\qquad V^{\mathsf t}=-V.
\]
There are $n(n+1)/2+n(n-1)/2=n^2$ parameters.
Equivalently, the forgetful map from the smooth unitary moduli
scheme has injective differential, since endomorphisms of an
abelian scheme are rigid; its image lies in this fixed space
and has the same dimension.  Thus the description is exact.
The restriction and normal projection in
\eqref{eq:doubling-hilbert-tangent} send $M$ to its off-diagonal
block $V$, up to a harmless transpose sign.  The obstruction
map has rank $n(n-1)/2$, its kernel has dimension $n(n+1)/2$,
and exactness gives the asserted Hilbert tangent dimension.
All these computations are over $k$; the skew-symmetric count
uses $2\ne0$.

If $\mathcal H\to S$ were flat at $h$, its finite presentation
and geometrically regular fibre there would make it smooth at
$h$.  Its tangent map would be surjective, contradicting the
positive rank $n(n-1)/2$ just computed.  This step uses the
smooth fibre, not tangent failure alone.  Nonzero Weil
projection is locally constant on the chosen cycle-parameter
components, so selecting the detecting union does not alter
the germ at $h$.  The nonflatness persists there.
\end{proof}

\begin{example}[A degree-$24$ detector at the split prime $5$]
\label{example-p1-doubling-prime-five}
Let $T:y^2=x^3-x$, take $B=T^4$ and $A=B\times B$ with the
Gaussian action of Proposition~\ref{proposition-p1-doubling-nonflat}.
The elliptic curve has eight points over $\mathbf F_5$:
the numbers above $x=0,1,2,3,4$ are $1,1,2,2,1$, and there
is one point at infinity.  Its Frobenius trace is $-2$, so it
is ordinary.  The rational prime $5$ splits in $\Q(i)$, the
splitting field of this decomposed CM seed.  After choosing
level-three data over a finite residue-field extension, the
coordinate fourfold is a detector of degree $24$.
Its Hilbert tangent dimension is $14$, its Hilbert fibre
dimension is $4$, and the unitary base dimension is $16$.
The parameter morphism is not flat at this detector.  Thus this
explicit good ordinary split reduction does not satisfy the
relative flatness condition in Proposition~\ref{proposition-p1-relative-detector}.
The split seed is not a full relative-Weyl CM point either:
its endomorphism algebra contains the matrix algebra coming
from the repeated factor.
\end{example}

\section{From a degree in the fibre to a degree on the base}
We now make the geometric input in Corollary~\ref{corollary-p1-jaswal-forcing} explicit. The image bound is very large because it counts equations for all cycles of a given degree.

\subsection{Equations for relative Chow forms}

We first work in a projective embedding with $N_\theta=N$.  Let
$X\subset\mathbf P^{N_\theta}_x\times\mathbf P^{N_\theta}_y$ be defined, over an
algebraically closed field of characteristic zero, by equations
$f_a(x,y)$ of bidegree $(2,2)$.  Additional equations on the parameter
$y$ will be imposed later.  Fix $r\geq2$ and $d\geq1$, and set
\begin{align*}
 c_d&=\binom{N_\theta+d}{d}^{r+1},&
 \ell_d&=(N_\theta+1)^d,& h_d&=(r+1)d,\\
 t_d&=\ell_d(h_d-1)+1,&
 b_d&=\binom{\ell_d+t_d-1}{t_d}.
\end{align*}

\begin{lemma}\label{lemma-p1-explicit-relative-chow}
In the projective space $\mathbf P^{c_d-1}$ of polynomials
$F(u_0,\ldots,u_r)$ of degree $d$ in each of the $r+1$ blocks of
$N_\theta+1$ variables, the pairs $(F,y)$ for which $F$ is the Chow form of
an effective $r$-cycle of degree $d$ supported on $X_y$ form a closed
set defined by bihomogeneous equations of bidegrees at most
$(b_d,2b_d)$.
\end{lemma}

\begin{proof}
We spell out a characterization of Chow forms used in
\cite[\S5.2, pp.~16--17]{GuerraPirola2009}.  For each choice of
$u_1,\ldots,u_r$, require the existence of points
$x_1,\ldots,x_d\in\mathbf P^{N_\theta}$ with the following properties:
\begin{enumerate}
\item the polynomials $F(u_0,u_1,\ldots,u_r)$ and
$\prod_{j=1}^{d}u_0(x_j)$ are proportional as polynomials in $u_0$;
\item $f_a(x_j,y)=0$ for every $a,j$;
\item $u_i(x_j)=0$ for all $1\leq i\leq r$ and $1\leq j\leq d$;
\item $F(v_0,\ldots,v_r)=0$ whenever all the $v_i$ pass through
one of the points $x_j$.
\end{enumerate}
Here proportionality is expressed by the $2$ by $2$ minors of the
two coefficient vectors.  This permits the first polynomial to be
zero.  The second is nonzero because each $x_j$ is a projective
point.  Points may repeat.

For clarity, this characterization includes nonreduced effective
cycles.  For a Chow form, the conditions hold for general
$u_1,\ldots,u_r$ by taking the intersection cycle with those
hyperplanes.  They hold for all choices because the incidence
conditions are closed and the points $x_j$ range over a projective
space.  Conversely, define $V_F$ to be the set of points $x$ such
that $F$ vanishes on every $(r+1)$-tuple of hyperplanes through $x$.
This is closed.  It has dimension at most $r$: otherwise every
$(r+1)$-tuple of hyperplanes would meet $V_F$, forcing $F=0$.
The asserted factorization for general $u_1,\ldots,u_r$ shows that
$V_F$ has an $r$-dimensional component.  Each such component has
its Chow form as an irreducible factor of $F$.  For general
$u_1,\ldots,u_r$, every zero of $F$ in the variable $u_0$ comes
from one of their intersection points with these components.
Consequently every factor of $F$ that depends on $u_0$ is one of
these Chow forms, with a positive multiplicity.  Their total degree
in $u_0$ is $d$, so their degrees already exhaust degree $d$ in
every block.  There is no remaining factor depending only on
$u_1,\ldots,u_r$.  The conditions $f_a(x_j,y)=0$ for general
linear sections imply that every component of the resulting cycle
is contained in $X_y$.  This proves the characterization.

We now bound its equations.  For an alternating matrix $A$, the
covector $x^tA$ passes through $x$, and every covector through a
nonzero $x$ has this form.  Expanding
\[
 F(x^tA_0,\ldots,x^tA_r)
\]
in the entries of the alternating matrices gives polynomials
$q_\alpha(F,x)$ that are linear in the coefficients of $F$ and
homogeneous of degree $h_d$ in $x$.  The fourth condition is
$q_\alpha(F,x_j)=0$ for all $\alpha,j$.

All four sets of incidence equations are homogeneous in each
$x_j$, of degree at most $h_d$.  Multiply each by all monomials
needed to give it multidegree $(h_d,\ldots,h_d)$ in the $d$
point blocks.  This does not change their zero set on
$(\mathbf P^{N_\theta})^d$.  Embed that product by Segre in
$\mathbf P^{\ell_d-1}$.  A polynomial of multidegree
$(h_d,\ldots,h_d)$ is the restriction of a degree-$h_d$
polynomial in Segre coordinates.  Adjoin the quadratic Segre
relations, multiplied by all monomials of degree $h_d-2$.
We have obtained a finite collection of homogeneous polynomials
$G_a$ of common degree $h_d\geq3$ in $\ell_d$ variables.  Their
coefficients are multihomogeneous in the remaining variables.
Each $G_a$ has degree at most one in $F$ and at most two in $y$.
The incidence projection over $(F,y,u_1,\ldots,u_r)$ is nonempty
exactly when the $G_a$ have a common projective zero.

Let $A=\mathbf C[z_1,\ldots,z_{\ell_d}]$ and
$J=(G_a)$.  The degree-$t_d$ Macaulay matrix is the matrix of
\[
 \bigoplus_a A_{t_d-h_d}\longrightarrow A_{t_d},\qquad
 (P_a)_a\longmapsto\sum_aP_aG_a.
\]
It has $b_d$ rows.  The common projective zero set is empty if and
only if this matrix has rank $b_d$.  One direction is immediate.
For the other, when there is no projective zero, choose
$\ell_d$ sufficiently general linear combinations of the $G_a$.
Successively avoiding the finitely many projective components
of the preceding intersection makes their common affine zero
set the origin.  They form a homogeneous system of parameters,
hence a regular sequence in the polynomial ring $A$.
The quotient by these combinations has Hilbert series
\[
 (1+z+\cdots+z^{h_d-1})^{\ell_d}.
\]
Consequently $A/J$ vanishes in all degrees at least
$t_d=\ell_d(h_d-1)+1$, as required.
This reasoning also covers specializations at which
some of the $G_a$ become zero.

It follows that nonemptiness is expressed by all maximal minors
of this matrix.  Each has degree at most $b_d$ in $F$ and at most
$2b_d$ in $y$.  Each column has a fixed multidegree in all the
parameter blocks, so every minor is multihomogeneous.  Requiring
the minors to vanish for every $u_1,\ldots,u_r$ amounts to
equating all their coefficients in these variables to zero.
This operation preserves the two stated degree bounds.  The
resulting equations are exactly the required relative Chow
equations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem-p1-theta-degree}]

Put $q=8$.  Mumford's moduli theorem gives an open subscheme
$M_q$ of a closed scheme
\[
 \overline M_q\subset\mathbf P^{q^g-1}
\]
defined by Riemann's quartic relations and the linear symmetry
relations.  It also gives a closed family
\[
 \overline A_q\subset\mathbf P^{q^g-1}\times\overline M_q
\]
defined over the base by equations of bidegree $(2,2)$; its
restriction to $M_q$ is the universal abelian scheme embedded
by the totally symmetric normalized line bundle of class
$q\theta$.  These are the theorem on p.~83 and the Further
Theorem on p.~84 of \cite{Mumford1967II}.  Only the existence of
the open subscheme is used.  The quartic scheme is not being
identified with a normal compactification.

We make the level convention precise.  A totally symmetric line
bundle in a given algebraic equivalence class is unique
\cite[p.~307]{Mumford1966I}.  Thus a principally polarized
abelian variety has a unique normalized totally symmetric bundle
of class $q\theta$; no choice of a symmetric representative of
$\theta$ adds a marking.  Conversely, a bundle of type
$(q,\ldots,q)$ has a Riemann form divisible by $q$, with
principal quotient.  A symmetric theta structure on this bundle
induces a symplectic marking on $A[q]$, and is induced by a
symplectic marking on $A[2q]$,
\cite[\S2, Remarks~2--4, pp.~318--320]{Mumford1966I}.

The stabilizer of this intermediate marking is exactly
\[
 \Gamma_g(q,2q)=
 \left\{\begin{pmatrix}A&B\\C&D\end{pmatrix}\in\Gamma_g(q):
 \operatorname{diag}(AB^t)\equiv
 \operatorname{diag}(CD^t)\equiv0\pmod{2q}\right\}.
\]
Here is a way to check that there is no unspecified covering
index in this identification.  Modulo $2q$, an element of
$\Gamma_g(q)$ is $I+q\left(\begin{smallmatrix}a&b\\c&-a^t
\end{smallmatrix}\right)$, with $b,c$ symmetric modulo $2$.
The diagonal blocks induce the identity on the theta structure
at level $q$.  Mumford's computation immediately after
Remark~3 on p.~319 says that the two off-diagonal blocks change
it by the sign character determined by
$\operatorname{diag}(b)$ and $\operatorname{diag}(c)$.
These signs vanish exactly when the two displayed congruences
hold, and all sign characters occur.  This gives the analytic
moduli space $\Gamma_g(q,2q)\backslash\mathcal H_g$ for the
same symmetric-theta-structure functor.  See also the explicit
identification in \cite[\S8A, p.~199]{LeFourn2019}; we do not
use the larger auxiliary coordinate system in that paper.
The group notation and its full symplectic action are also
given in \cite[\S1, p.~3]{FreitagSalvatiManni2016}.
For even $q$ the displayed congruence subgroup is normal in
$\operatorname{Sp}_{2g}(\mathbf Z)$ and contains
$\Gamma_g(2q)$.

One can see directly that these are the theta coordinates being
used here.  In the standard analytic trivialization their basis is
\[
 \vartheta_a(z,\tau)=
 \sum_{m\in\mathbf Z^g}
 \exp\!\left(\pi i q(m+a/q)^t\tau(m+a/q)
       +2\pi i q(m+a/q)^tz\right),
 \qquad a\in(\mathbf Z/q\mathbf Z)^g.
\]
The translations by the two standard $q$-torsion subgroups
act on this basis by permutations and diagonal characters,
respectively.  It is therefore the Schr\"odinger basis singled
out by the marking and by
\cite[Proposition~3 and Theorem~2, pp.~295--298]{Mumford1966I}.
At $z=0$ these are exactly the $f_{a,q}$ of
\cite[Introduction, p.~1]{FreitagSalvatiManni2016}.
The symplectic generators act projectively on these $q^g$
coordinates by permutations, by
$\vartheta_a(0,\tau+B)=\exp(\pi i a^tBa/q)\vartheta_a(0,\tau)$
for integral symmetric $B$, and by the finite Fourier matrix
$(\exp(-2\pi i a^tb/q))_{a,b}$ for
$\tau\mapsto-\tau^{-1}$.  Poisson summation gives the last
formula up to a common scalar.  In particular the resulting
projective matrices are algebraic and independent of $\tau$.

Let $J\in\operatorname{Sp}_{2g}(\mathbf Z)$ be multiplication by
$i$ or by $\omega$ on the prescribed lattice, and let $T_J$ be
its projective theta matrix.  The fixed locus of $T_J$ is defined
by the quadratic equations
\[
 (T_Jy)_a y_b-(T_Jy)_b y_a=0.
\]
Write $W_J$ for its intersection with $\overline M_q$.
The chosen connected unitary component at theta level, denoted
$S_\theta$, is open in $W_J$.

Here is a direct verification of this last assertion, including
the possible issue of extra automorphisms at special points.
On the Siegel upper half space, the locus fixed by $J$ is the
unitary domain for the given Hermitian lattice; for signature
$(n,n)$ it is connected and has dimension $n^2$.
Let $\Gamma=\Gamma_g(q,2q)$.  It is torsion-free and is
normalized by $J$.  The inverse image of the fixed locus of $J$
on $\Gamma\backslash\mathcal H_g$ is the union of the fixed
loci of elements in the coset $\Gamma J$.  These loci are
disjoint: if two elements in that coset fix the same point,
their quotient belongs to $\Gamma$ and to its finite point
stabilizer, so they coincide.  The union is locally finite by
proper discontinuity.  The image of the connected locus fixed
by $J$ is consequently an open and closed component of the
fixed locus on $M_q$; analytic and algebraic connected components
agree for this complex algebraic fixed locus.  Its arithmetic group is
$\Gamma\cap Z_{\operatorname{Sp}}(J)$, by the same stabilizer
argument.  This is exactly $S_\theta$.  Since $M_q$ is open in
$\overline M_q$, it follows that $S_\theta$ is open in $W_J$.
This argument permits additional automorphisms of an individual
abelian variety; it uses only the torsion-freeness of the level
group.

There is no extra determinant index in identifying this group
with the prescribed determinant-balanced unitary family.
An integral isometry has $K$-determinant in $\mathcal O_K^\times$,
and these units are roots of unity.  Every nontrivial such root
$\zeta$ satisfies $N_{K/\mathbf Q}(\zeta-1)\leq4$.
Thus congruence to one modulo $3$, or modulo $8$, forces that
determinant to be one.  At both levels the arithmetic group
therefore lies in the special unitary group, as required.

\smallskip\noindent\emph{The polarization on the base.}

Let $\lambda$ be the determinant of the Hodge bundle and let
$H$ be the hyperplane class of the theta-null map on $M_q$.
Then
\[
 H=\tfrac12\lambda\quad\hbox{in }\operatorname{Pic}(M_q)\otimes\mathbf Q.
\]
One can obtain this identity either from the determinant-bundle
formula or directly from Grothendieck--Riemann--Roch.
For the direct calculation, write $\pi:A\to M_q$ for the
universal family and $L$ for its normalized symmetric marking
line bundle.  Symmetry and normalization give
$[m]^*L\simeq L^{m^2}$.  Comparison with the degree $m^{2g}$
of $[m]$ shows that
$\pi_*c_1(L)^{g+1}=0$ rationally.  The relative tangent bundle
is the pullback of the dual Hodge bundle.  Since
$\operatorname{rank}\pi_*L=q^g$, Riemann--Roch gives
\[
 c_1(\pi_*L)=-\frac{q^g}{2}\lambda.
\]
The theta marking gives $\pi_*L=V\otimes M$ for a line bundle
$M$, by uniqueness of the theta-group representation.
Evaluation at the identity, where the normalized $L$ is trivial,
identifies $M$ with the pullback of $\mathcal O(-1)$ under the
theta-null map; this is the projective construction in
\cite[pp.~80--82]{Mumford1967II}.
Thus its first Chern class is $-q^gH$, proving the identity.

The theta-null map extends everywhere on the Siegel
Baily--Borel compactification.  Its normalization description
and the fact that it need not give a normal image are recalled
in \cite[Introduction, pp.~1--2]{FreitagSalvatiManni2016};
see also the normalization correction in
\cite[\S11, p.~228]{Mumford1967III}.  The absence of a base
locus can be seen on each rational boundary component: at a
standard boundary component, theta constants with zero indices
in the degenerating directions restrict to the theta constants
of the lower-dimensional abelian variety.  Those have no common
zero at its origin.  The finite Fourier transformation law
handles the other boundary components.  The map is finite,
since its hyperplane bundle is a positive rational multiple of
the ample Hodge bundle.  The Shimura map from the unitary base
extends to Baily--Borel compactifications
\cite[\S3.3]{DawJavanpeykarKuhne2020}, so the same theta
map is available on $S_\theta^{\rm BB}$.

We compute the unitary canonical class, rather than importing
the Siegel canonical weight.  On the unitary base the Hodge
bundle splits into its $K$-eigensubbundles
$E_\sigma\oplus E_{\bar\sigma}$, both of rank $n$.
The polarization identifies $E_{\bar\sigma}$ with
$(V_\sigma/E_\sigma)^\vee$ for the rank-$2n$ flat bundle
$V_\sigma$.  The cotangent bundle of the unitary domain is
$E_\sigma\otimes(V_\sigma/E_\sigma)^\vee$.  Therefore
\begin{align*}
 \det\Omega^1_{S_\theta}
 &= (\det E_\sigma)^n\otimes\det(V_\sigma/E_\sigma)^{-n}\\
 &=\bigl(\det(E_\sigma\oplus E_{\bar\sigma})\bigr)^n
 =\lambda^{\otimes n}.
\end{align*}
The Baily--Borel boundary of a signature-$(n,n)$ unitary
component has codimension at least $2n-1\geq3$.  On a normal
variety, restriction of line bundles to the complement of a
codimension-at-least-two set is injective.  Apply this after
clearing the denominators in the rational Picard identities.
For the Baily--Borel canonical bundle $\mathcal L_{\rm BB}$
and the extended theta map $\vartheta$ we obtain
\[
 c_1(\mathcal L_{\rm BB})
   =2n\,\vartheta^*c_1(\mathcal O(1))
   =g\,\vartheta^*c_1(\mathcal O(1)).
\]
This also proves directly that the restricted theta map is
finite.  The moduli theorem identifies $M_q$ itself with its
open projective theta image, with the same marking checked
above.  Thus this finite map is an embedding on $S_\theta$;
in particular it has generic degree one on every subvariety
of the open base.  For every
irreducible closed $Z\subset S_\theta$ of dimension $j$,
the projection formula gives the exact equality
\begin{equation}\label{eq:unitary-theta-degree}
 \deg_{\rm BB}Z=g^j\deg\overline{\vartheta(Z)}.
\end{equation}
The closure on the right is in theta projective space.  No
normality of that closure is required.

\smallskip\noindent\emph{Projection and change of level.}

For a cycle of theta degree at most $D$, its degree in the
fiber embedding by $8\theta$ is at most $k=8^nD$.
For each $1\leq d\leq k$, apply
Lemma~\ref{lemma-p1-explicit-relative-chow} with $r=n$ to
$\overline A_q$.  Add the quartic equations of
$\overline M_q$ and the quadratic equations of $W_J$.
The resulting closed set in
$\mathbf P^{c_d-1}\times\mathbf P^{N_\theta}$ is defined by equations
of bidegrees at most $(2b_d,2b_d)$.  Its restriction over
$S_\theta$ is the required relative Chow space.  Because
$S_\theta$ is open in $W_J$, the closures of its irreducible
components are irreducible components of this closed set.
Multiply each equation by all monomials needed to reach
bidegree $(2b_d,2b_d)$; this preserves its zero set on the
product.  After the Segre embedding, these are equations of
degree $2b_d$; adjoin the quadratic Segre relations.
To bound the sum of component degrees for equations of degree $e$ in $\mathbf P^R$, start with the whole ambient space with weight $e^R$. Keep a component of dimension $j$ with weight $e^j$ times its degree. At each successive equation a contained component keeps its weight; the sum of the weights of the new components of a proper cut is at most the previous weight by B\'ezout. Removing repetitions decreases the sum. Applying this to the Segre equations bounds total degree by
\[
 (2b_d)^{(N_\theta+1)c_d-1}.
\]
Put $e=2b$. All quantities increase with $d$, so the sum for
$1\leq d\leq k$ is at most $k e^R$.

The degree of the image of a projective parameter component
under projection to the base is at most its Segre degree.
Indeed, intersect its image with general base hyperplanes,
and then intersect the resulting fibers with general Segre
hyperplanes; the latter contribute a positive integer over
every point of the former.  The nonnegativity of mixed
intersection degrees gives the stated inequality.  On the relative Chow space detection is constant on connected components. Indeed pass from each projective tuple of Hilbert schemes in Lemma~\ref{lemma-p1-parameters} to its seminormalization and map it to the Chow space by its fibrewise fundamental cycle, using the Hilbert-to-Chow morphism \cite[Section~3.1, (3.8)]{Kollar}. Addition is multiplication of Chow forms. These proper maps cover the Chow space. Their detecting and nondetecting parts have disjoint closed images which cover it, because the fundamental cycle determines its class. This proves the assertion for the reduced Chow parameter space used here.  Properness and the same argument
therefore bound the total theta degree of its image by
$k e^R$.  Repeated images are counted only once.  Applying
\eqref{eq:unitary-theta-degree}, and using $0\leq j\leq s$,
gives the theta-level bound $g^s k e^R$.  For the definition
using irreducible detectors, the image is unchanged: an
effective sum with nonzero projected class has an
irreducible component with nonzero projected class and no
larger degree.

Finally take the common cover of $S_\theta$ and the
principal-$3$ component $S$.  Its degree over $S_\theta$
is at most
\[
 |\operatorname{Sp}_{2g}(\mathbf F_3)|=I_g,
\]
because the corresponding index is the size of an image of
the theta-level arithmetic group modulo $3$.  Principal
level $48$ is contained in the intersection, so both maps
are finite level changes.  On their Baily--Borel
compactifications the canonical bundles pull back to the
canonical bundle of the common cover
\cite[\S3.2]{DawJavanpeykarKuhne2020}.  The cycle detector
condition is unchanged by level structure.  Over the open
base these finite maps are etale.  Thus for any irreducible
component of a detector locus the sum of the degrees of
its inverse-image components is its degree times the
covering degree, by the projection formula.  Mapping the
common cover to $S$ can only decrease total degree, since
each image component is counted once and each mapping
degree is a positive integer.  Multiplying the preceding
bound by $I_g$ proves
Theorem~\ref{theorem-p1-theta-degree}.

The calculation is geometric.  The auxiliary theta level
and its projective matrices may be defined over a larger
number field, but the detector locus on the original
principal-$3$ family retains its original field of
definition.  No field-extension factor is added to the
geometric degree bound.

The same bound holds when total degree is defined as
$\sum_Z\max(1,\lceil\deg_{\rm BB}Z\rceil)$ over geometric
irreducible components.  Indeed, on the common theta and
principal-$3$ cover the degree of the closure of each component
meeting the open base is an integer: it is a positive integral
covering degree times $g^{\dim Z}$ times a theta projective degree.
If such a component $\widetilde Z$ maps finitely onto a component
$Z$ on the principal-$3$ base, the projection formula gives
$\deg_{\rm BB}\widetilde Z=m\deg_{\rm BB}Z$ for an integer
$m\geq1$.  Positivity and integrality therefore imply
\[
 \max(1,\lceil\deg_{\rm BB}Z\rceil)
 \leq\deg_{\rm BB}\widetilde Z.
\]
Choose one covering component for each distinct image component;
the components so chosen are distinct.  The preceding bound on
the total degree upstairs thus bounds this rounded total degree
downstairs as well.

For the final assertion the theta-level base closure is an $s$-dimensional component cut out by equations of degree at most four in $\mathbf P^N$. Its weighted degree, $4^s$ times its degree, is at most $4^N$ by the same successive-intersection argument. The polarization and level comparison give the factor $I_g g^s$.\end{proof}
\section{What remains open}
The main question is whether the bound in Theorem~\ref{theorem-p1-family} exists for each prescribed special family and Hodge section. Pointwise CM algebraicity gives a sequence of finite minima. The missing assertion is boundedness of that sequence. At one fixed fibre Proposition~\ref{proposition-p1-certificate} answers a different question: it bounds the exceptional primes for each proposed degree, given equations. Neither the fibre equations nor their coefficients are uniformly bounded here as the CM point varies. In relative dimension at most five the bound exists, by the theorems recalled in the introduction. For unitary families of Weil type the criteria of the section on Weil families reduce the algebraicity of the Weil classes on all fibres to one detector at one point: a point where the cycle parameter space is flat over the base, or a relative-Weyl CM point whose discriminant exceeds the explicit threshold.

\paragraph{Authorship and records.} This paper was written by AI systems: GPT-6 Astra (OpenAI), in ChatGPT Pro mode, produced its arguments and text in November and December 2026, and Claude Opus~5.5 (Anthropic) at effort max checked them and wrote the final version in January 2027. Beyond the mathematics already in the literature, the new mathematics of this paper has not yet been reviewed and understood in full by a human reader. This statement is a summary. The full record of how the results were found and checked, with the programs and the reports of the checks, is in the \href{\workbenchurl}{algebraic cycles and motives workbench}, and the \href{\recordurl}{permanent records} identify its statements. Our text is dedicated to the public domain under CC0~1.0.

\end{document}